\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amsmath,amsthm,amsfonts,amssymb,enumitem,braket,xcolor,booktabs}
\usepackage{microtype,xspace,etoolbox,needspace,hyperref}
\IfFileExists{biblatex.sty}{%
    \usepackage[backend=biber,style=alphabetic,maxbibnames=99]{biblatex}
    \addbibresource{refs.bib}
}{%
    \newcommand{\printbibliography}{\bibliographystyle{alpha}\bibliography{refs}}
}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\allowdisplaybreaks[1]
\newcommand{\defeq}{\coloneqq}
\newcommand{\of}[1]{\left( #1 \right)}
\newcommand{\ofc}[1]{\left\{ #1 \right\}}
\newcommand{\ofb}[1]{\left[ #1 \right]}

\newcommand{\lmax}{\lambda_{\mathrm{max}}}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\EPRs}{\mbox{\sc EPR\hspace{-.4mm}*\hspace{-.3mm}}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{algorithm}{Algorithm}
\crefname{algorithm}{Algorithm}{Algorithms}
\AtBeginEnvironment{theorem}{\par\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\par\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\par\Needspace{5\baselineskip}}
\AtBeginEnvironment{algorithm}{\par\Needspace{4\baselineskip}}
\hypersetup{bookmarksnumbered=true,pdftitle={Classical Algorithms for Lee-Yang Hamiltonians},pdfauthor={James Sud},colorlinks=true,linkcolor=blue,filecolor=magenta,urlcolor=blue,citecolor=violet}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\poly}{\operatorname{poly}}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\LL}{\mathcal L}
\newcommand{\Om}{\Omega}
\newcommand{\DD}{\mathcal D}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tO}{\widetilde O}
\newcommand{\op}{\mathrm{op}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arctanh}{\operatorname{arctanh}}

\begin{document}
\title{Classical Algorithms for Lee-Yang Hamiltonians}
\author{James Sud\thanks{University of Chicago, jsud@uchicago.edu}}
\date{\today}
\maketitle

\begin{abstract}
We give randomized classical algorithms for estimating the partition function and ground energy of Lee-Yang Hamiltonians on arbitrary interaction graphs. The algorithms run in polynomial time for the ferromagnetic XYZ model and for real fermionic Lee-Yang Hamiltonians, and in quasi-polynomial time for general Suzuki-Fisher and general fermionic Lee-Yang Hamiltonians.
\end{abstract}

\paragraph{AI Methodology.}
The following document is a technical note. AI was used for most of the discovery and writing. The purpose is to make the algorithms available so that they can be 1) formally verified, 2) further improved (e.g. by improving degrees of polynomials and converting quasi-polynomial algorithms to polynomial), and 3) understood and synthesized by the public. As such, the exposition is kept brief, with the intent of providing more thorough exposition in a follow up work. This AI methodolgy section follows the format proposed by the September 2026 working group at the Simons Institute.\footnote{September 2026 Working Group, \href{https://simons.berkeley.edu/AITCSreport?inline=}{\emph{AI and TCS: The Next Six Months}}, Simons Institute for the Theory of Computing}

\begin{center}
    \renewcommand{\arraystretch}{1.12}
    \begin{tabular}{@{}l@{\hspace{3em}}c@{}}
        \hline
        \textbf{Activity} & \textbf{AI used} \\
        \hline
        Asking the research question  & No  \\
        Coming up with the approach   & Yes \\
        Proof development             & Yes \\
        Writing and exposition        & Yes \\
        Checking for bugs             & Yes  \\
        Other supporting tasks        & Yes \\
        \hline
    \end{tabular}
\end{center}

\paragraph{Details.}
This work began with a series of conversations with Claude Fable 5.2 and ChatGPT Astra 6.2 on extending the Markov chain Monte Carlo methods of \cite{bravyi2016,rayudu2025} to the EPR problem \cite{king2022}, a special case of the ferromagnetic XXZ model. Chen and Liu~\cite[Corollary~C.17]{chen2026} then promptly solved this problem (see also \cite{openai2026}). Astra 6.3 was asked to extend these techniques to the ferromagnetic XYZ model. After a series of discussions, an FPRAS was found. A request to generalize these results to non-stoquastic $2$-local spin models that were still Lee-Yang led to the quasi-polynomial algorithm for Suzuki-Fisher Hamiltonians. A request to further generalize the techniques to fermionic Lee-Yang Hamiltonians led to another quasi-polynomial algorithm, and a polynomial algorithm when the coefficients are real. Astra 6.3 wrote a draft of the manuscript and helped with subsequent improvements. The author wrote the title and the original versions of the abstract and AI methodology section, and lightly edited the main body. The author is familiar with the high-level structure of the proofs, but has not verified every argument.

\section{Introduction}\label{sec:intro}
Let $H$ be a Hamiltonian on $n$ qubits or $n$ fermionic modes. We aim to estimate the partition function and ground-state energy of $H$,
\begin{align*}
 Z(\beta)\defeq\tr e^{-\beta H},\quad
 E_0\defeq\lambda_{\min}(H).
\end{align*}
Write $L$ for the bit length of the input, including the list of sites, the terms of $H$ and the numerical parameters. We take the real and imaginary parts of the input data to be rational. Let $W$ be the sum of the bounds on the term norms specified in \cref{sec:models}. Write $B=\beta W$, where $\beta\ge0$ and $0<\eps\le 1/2$. We count $B$ and $1/\eps$ by value.

We study these problems for three families of Hamiltonians, all of which satisfy Lee--Yang zero-freeness theorems~\cite{lee1952,asano1970,suzuki1971,wong2026,rayudu2026b}. These are the ferromagnetic XYZ model, Suzuki--Fisher Hamiltonians, and fermionic Lee--Yang Hamiltonians.

\subsection{Main results}\label{sec:main_results}
We give classical algorithms for all three families. For fermions we distinguish the case where the data are real in a common orbital basis.

\begin{theorem}\label{thm:main}
There are randomized classical algorithms that, with probability at
least $3/4$, estimate $Z(\beta)$ to relative error $\eps$ or $E_0$ to
additive error $\eps W$. Their running times are as follows.
\begin{center}
\normalfont
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Hamiltonian & Partition function & Ground energy\\
\midrule
Ferromagnetic XYZ & $\poly(L,1+B,1/\eps)$ & $\poly(L,1/\eps)$\\
Suzuki--Fisher & $\poly(1/\eps)\,Q(L+B)$ & $Q(L+1/\eps)$\\
Real fermionic Lee--Yang & $\poly(L,1+B,1/\eps)$ & $\poly(L,1/\eps)$\\
General fermionic Lee--Yang & $\poly(1/\eps)\,Q(L+B)$ & $Q(L+1/\eps)$\\
\bottomrule
\end{tabular}
\end{center}
Here $Q(u)=\exp(O(\log^2(2+u)))$.
\end{theorem}

\noindent
We give the precise definitions of each family, explicit running times,
and references to the corresponding proofs in \cref{sec:models}.

\subsection{The three families}\label{sec:models}

\paragraph{Suzuki--Fisher.}
Write $H=-K$. For ordered edges $e=ij$ and Pauli operators $X,Y,Z$, let
\begin{align}
 K&=\sum_{e=ij}\of{J_e Z_iZ_j+
    \sum_{\alpha,\gamma\in\{x,y\}}(C_e)_{\alpha\gamma}
                  \sigma_i^\alpha\sigma_j^\gamma}
    +\sum_i(h_i^x X_i+h_i^y Y_i+h_i^z Z_i),\label{eq:sf}\\
 &\hspace{22mm} C_e\in\R^{2\times2},\qquad
 \norm{C_e}_{\op}\le J_e,\qquad h_i^\alpha\in\R,\qquad h_i^z\ge0.\notag
\end{align}
The constraint $\norm{C_e}_{\op}\le J_e$ ensures that all edges have a common dominant ferromagnetic axis. For this model $W=\sum_e 3J_e+\sum_i\sum_\alpha|h_i^\alpha|$. We count each field separately. For $m$ terms with polylogarithmically many bits per coefficient, the Hamiltonian description has length $\tO(n+m)$, which is $\tO(n^2)$ on a simple graph.

\begin{theorem}[Suzuki--Fisher]\label{thm:sf}
For $H$ as in \eqref{eq:sf}, the bit costs of estimating $Z(\beta)$ and $E_0$ are, respectively,
\begin{align*}
 \eps^{-2}\exp\of{O\of{\log^2(2+L+B+\log(2/\eps))}}
 \quad\text{and}\quad
 \exp\of{O\of{\log^2(2+L+1/\eps)}}.
\end{align*}
\end{theorem}
\noindent
\Cref{sec:spin} reduces the problem to contracting a Lee--Yang tensor.
We prove the partition function and ground energy bounds in
\cref{sec:qpproof,sec:energy}, respectively.

\paragraph{Ferromagnetic XYZ.}
In \eqref{eq:sf} take $C_e=\diag(V_e,U_e)$ and $h_i^y=0$. Thus the
two-qubit terms in $K$ are
\begin{align}
 J_e Z_i Z_j+U_e Y_iY_j+V_e X_iX_j,\qquad
 J_e\ge\max\{|U_e|,|V_e|\}.\label{eq:xyz}
\end{align}
In particular, $(J,U,V)=(1,-1,1)$ gives
$4\ket{\Phi^+}\bra{\Phi^+}-I$, where
$\ket{\Phi^+}=(\ket{00}+\ket{11})/\sqrt2$. This is the EPR
interaction of King~\cite{king2022}, up to scaling and a shift.
More generally, $(J,U,V)=(1,-b,-1)$ for $-1\le b\le1$ gives the
\EPRs\ family of Marwaha and Sud~\cite[Eq.~(2)]{marwaha2026},
since the corresponding term of $H$ is $XX+bYY-ZZ=2K_{\mathrm{EPR}}^b-bI$ in their notation.
We use the same $W$ and $L$ as above.

\begin{theorem}[Ferromagnetic XYZ]\label{thm:xyz}
For the model in \eqref{eq:xyz}, let $m$ count the nonzero terms and put
\begin{align*}
 d=\max\ofc{\max_i\of{\sum_{e\ni i}3J_e+|h_i^x|+h_i^z},\ \sum_i h_i^z},
 \qquad S=C(1+B+\beta d\sqrt B)
\end{align*}
for a sufficiently large absolute constant $C$. The numbers of arithmetic
and random access operations for estimating $Z(\beta)$ and $E_0$ are, respectively,
\begin{align}
 \tO\of{n+(mS)^4(1+B)\eps^{-2}}
 \quad\text{and}\quad
 \tO\of{m+n^5\eps^{-13}}.\label{eq:xyztime}
\end{align}
For a simple graph with coefficients bounded by one and $\beta\ge1$,
the first bound is $\tO(n^{18}\beta^7\eps^{-2})$.
The bit costs are polynomial in $L,1+B,1/\eps$ and $L,1/\eps$, respectively.
\end{theorem}
\noindent
We prove the first bound in \cref{sec:xyzproof} using the walk of
\cref{sec:chain}. The second uses a shorter product, analyzed in
\cref{app:direct} (\cref{prop:direct}).

\paragraph{Fermionic Lee--Yang.}
We use the class of Rayudu, Misawa, Zhao and Takahashi~\cite[Definition~1]{rayudu2026b}.
Let $a^\dagger(v)=\sum_i v_i a_i^\dagger$, $a(v)=a^\dagger(v)^\dagger$
and $n(v)=a^\dagger(v)a(v)$. For orthonormal $v,w\in\C^n$ put
\begin{align}
 q^\pm_{v,w}\defeq \tfrac12\of{I-n(v)-n(w)}
  \ \pm\ \tfrac12\of{a^\dagger(v)a^\dagger(w)-a(w)a(v)}.\label{eq:q}
\end{align}
Each $r_k,s_k$ below can be any such operator, with its own pair and sign.
The Hamiltonian on the full Fock space is
\begin{align}
 H&=H_0-\sum_{k=1}^m U_k(r_ks_k+s_k^\dagger r_k^\dagger),\qquad U_k\ge0,
 \label{eq:fermion}\\
 H_0&=\sum_{ij}A_{ij}a_i^\dagger a_j+
 \tfrac12\sum_{ij}\of{D_{ij}a_i^\dagger a_j^\dagger+
 \overline{D_{ij}}a_j a_i},\qquad A=A^\dagger\succeq0,\quad D^\top=-D.\notag
\end{align}
The mode pairs may overlap and all the data
may be complex subject to the displayed conditions. For this model
$W=\tr A+\sum_{i<j}(|\re D_{ij}|+|\im D_{ij}|)+2\sum_k U_k$.
Indeed the number-conserving part has norm $\tr A$, each pairing term has
norm $|D_{ij}|$, and $\norm{q^\pm_{v,w}}=1$.
With polylogarithmically many bits per entry, the matrices and orbital vectors take
$\tO(n^2+mn)$ bits to specify, or $\tO(n^3)$ when $m=O(n^2)$.

\begin{theorem}[Real fermionic Lee--Yang]\label{thm:realferm}
Suppose that $A,D$ and all the orbital vectors in \eqref{eq:fermion}
are real. The numbers of arithmetic and random access operations for
estimating $Z(\beta)$ and $E_0$ are, respectively,
\begin{align}
 \tO\of{(n+m)^8(1+B)^{17}\eps^{-2}}
 \quad\text{and}\quad
 \tO\of{(n+m)^8(1+n/\eps)^{17}}.\label{eq:realtime}
\end{align}
The bit costs are polynomial in $L,1+B,1/\eps$ and $L,1/\eps$,
respectively. These polynomial bit bounds also hold if there is a
common orbital basis in which $A,D$ and the supplied $q$'s are real,
even if the basis is not given.
\end{theorem}
\noindent
\Cref{sec:pf} gives the Pfaffian formula for the weights.
We prove \eqref{eq:realtime} in \cref{sec:realproof}.
\Cref{app:basis} shows how to find a real basis and when we can
change the factors of an interaction to make them real.

\begin{theorem}[General fermionic Lee--Yang]\label{thm:ferm}
For $H$ as in \eqref{eq:fermion}, the bit costs of estimating $Z(\beta)$ and
$E_0$ are, respectively,
\begin{align*}
 \eps^{-2}\exp\of{O\of{\log^2(2+L+B+\log(2/\eps))}}
 \quad\text{and}\quad
 \exp\of{O\of{\log^2(2+L+1/\eps)}}.
\end{align*}
\end{theorem}
\noindent
\Cref{sec:ferm} gives the reduction, and \cref{app:gauss} proves the
Gaussian trace formula used there. We finish the proof in
\cref{sec:qpproof,sec:energy}.

\Needspace{5\baselineskip}
\phantomsection\label{proof:main}
\begin{proof}[Proof of \cref{thm:main}]
The polynomial bounds follow from \cref{thm:xyz,thm:realferm}.
For \cref{thm:sf,thm:ferm}, the last calculation in \cref{sec:qpproof}
separates the dependence on $\eps$ in the partition function bounds.
The ground energy bounds are those of \cref{sec:energy}.
\end{proof}

\subsection{Overview of the algorithms}\label{sec:overview}

\paragraph{Ferromagnetic XYZ.}
We follow the quantum Monte Carlo approach of Rayudu and Takahashi~\cite{rayudu2025}.
First rotate to a stoquastic basis and Trotterize. The trace of the
product is a sum of nonnegative weights over assignments of bits to
the wires between gates. We reduce counting to sampling by changing
the temperature and estimating ratios of successive partition functions.
To sample, we run a worm walk which temporarily allows two wires
to have unequal bits at their endpoints. We read the walk only when
the bits agree across every wire. The main step is to prove that this
return chain mixes rapidly. We do so using a signed flow inspired by
\cite{openai2026}. We give the flow in \cref{app:flow}.

\paragraph{Real fermions.}
Here we expand the product according to which terms occur.
Why should these terms be nonnegative? For real data we can write
each insertion as a product of two linear forms. Moving the forms
of one kind past the others gives two conjugate Pfaffians. Thus the
weight is a squared modulus. We use the same signed flow as for XYZ,
this time on a single tensor with many ports (\cref{sec:pfwalk}).

\paragraph{The general case.}
For Suzuki--Fisher and general fermionic Lee--Yang Hamiltonians
the weights can be complex. A multiaffine polynomial $F$ is
\emph{Lee--Yang} if it does not vanish when every variable is in
the open unit disk $\D$. We identify a tensor on binary indices
with the polynomial whose coefficient of $\prod_{i\in S}z_i$ is the
entry with ones on $S$. For spins, $F$ is the product of the gate
polynomials. Matching each output bit to the next input bit and
closing the wires gives the trace. For fermions, $F$ is a Gaussian
trace and each pair of auxiliary variables recovers an interaction.

Contracting one wire means summing over its two equal-bit assignments.
For $G(x,y)=a+bx+cy+dxy$ and $|z|=1$,
\begin{align}
 \LL_{xy}G\defeq a+d
 =\frac{G(z,\bar z)+G(-z,-\bar z)}{2}.\label{eq:contract}
\end{align}
Suppose all the other wires have been contracted. After damping
the variables by $0<s<1$, the Lee--Yang property lets us choose
$z$ so that the two summands have the same phase. Sampling a sign
with probability proportional to the modulus of its summand and
dividing that summand by twice its probability gives $a+d$ exactly.

We now open the wires one at a time. At each step we condition on
the signs and phases already chosen. At the end we only need to
evaluate $F$ once and divide by $\prod_{j=1}^M 2p_j$, where
$p_j$ is the conditional probability of the sign we chose on wire $j$.

Computing these probabilities exactly would require contracting
all the remaining wires. Instead we predict the log ratio of the two
summands from estimates at smaller values of $|s|$. Accuracy
$O(1/\sqrt M)$ per prediction suffices for bounded relative variance
over $M$ wires (\cref{lem:walk}). The recursion in \cref{thm:contract}
has one level for each change of scale in $s$. Finally, we vary the damping with the time step and extrapolate
to zero time step, removing both errors at once.

\subsection{Related work}\label{sec:related}
Lee and Yang proved their zero-freeness theorem for the ferromagnetic
Ising model~\cite{lee1952}. Asano extended it to the ferromagnetic
Heisenberg model~\cite{asano1970}, and Suzuki and Fisher to a larger
class of spin systems~\cite{suzuki1971}. Wong et al.~\cite{wong2026}
studied Lee--Yang tensors in Hamiltonian complexity. Wei~\cite{wei2026}
and Hofgard~\cite{hofgard2026} showed that, up to scalars, the
Suzuki--Fisher Hamiltonians are precisely the qubit Hamiltonians whose
Gibbs tensors are Lee--Yang at every inverse temperature in a fixed basis.
Spectral gap bounds give polynomial-time quantum algorithms for
ground energies~\cite{rayudu2026a,bravyi2026}. Rayudu et al.~\cite{rayudu2026b}
proved a fermionic Lee--Yang theorem and obtained a quantum algorithm
for the corresponding ground energy problem.

As in Barvinok's interpolation method~\cite{barvinok2016,patel2017},
our quasi-polynomial algorithms approximate an analytic logarithm in
a zero-free region. See also \cite{harrow2020} for quantum partition
functions. Here we interpolate the log ratio for one wire and use it
to sample a sign. Wei~\cite{wei2026} gives a
deterministic classical algorithm for Suzuki--Fisher ground energies
at bounded degree and local strength with a fixed positive longitudinal
field. For a different use of zero-freeness to prove rapid mixing,
see \cite{chen2024}.

Our polynomial-time algorithms build on the work of Bravyi and
Gosset~\cite{bravyi2016} and Rayudu and Takahashi~\cite{rayudu2025}
on the XY model, and on recent work on counting common bases of
matroids~\cite{openai2026,chen2026}. For fermions, Rayudu et
al.~\cite{rayudu2026c} give a polynomial-time algorithm for partition
functions of Hubbard models with Kramers symmetry. Yang et
al.~\cite{yang2026} estimate ground energies for conjugate-pair
orbital interactions using squared determinants. Our Pfaffian
expansion allows a nonzero pairing matrix $D$ and overlapping
interaction orbitals.

\section{Contracting a Lee--Yang polynomial}\label{sec:contraction}

Pair the $2M$ variables of a Lee--Yang polynomial $F$ in any order.
For $|s|<1$, let
\begin{align*}
 P_0(s;z)&=F(sz),&
 P_j(s;z)&=\LL_j\cdots\LL_1 P_0(s;z).
\end{align*}
The argument $z$ of $P_j$ specifies the remaining $2(M-j)$ variables.
We will only query $|z_i|\le1$. Fix $0<\nu\le1$. Relative error $\xi$ for a complex
number $P$ means $|\widehat P/P-1|\le\xi$.

\begin{theorem}[Pair contraction]\label{thm:contract}
Suppose $F(w)$ can be evaluated to relative error $2^{-b}$ in polynomial
time in the description length, $M,b$ and $\log(2/\nu)$ for
$|w_i|\le 1-\nu$, with polynomial-time access to the coordinates.
For $|s|\le1-\nu$ we can estimate any $P_j(s;z)$ to relative error
$\xi\le1/2$ with probability at least $3/4$. For
$N=2+M+\log(2/\nu)$ the bit cost is at most
\begin{align}
 \poly(L)\,\xi^{-2}\poly(\log(2/\xi))\,
 N^{O(1+\log\log(3+M)+\log(1/\nu))}.\label{eq:time}
\end{align}
Here $L$ includes the description of the evaluator and its input data,
and the polynomial cost of evaluation has fixed degree.
\end{theorem}

\paragraph{A section on one wire.}
Fix the other free variables and write $G(x,y)=P_{j-1}(s;z,x,y)$.
For $s\ne0$ every prefix is nonvanishing when its free variables
have modulus less than $1/|s|$. Indeed, if
$G(x,y)=a+bx+cy+dxy$ has this property, factoring $G(t,t)$ gives
$|d/a|\le |s|^2$. Hence $a+d\ne0$ and the claim follows by induction.
At $s=0$ all the prefixes are $F(0)$. For $x=e^{\ii\theta}$ set
\begin{align}
 G_\pm&=G(\pm x,\pm\bar x),&
 q_\pm&=\frac{G_\pm}{2P_j(s;z)},&
 H_\theta(s)&=\Log\frac{G_+}{G_-},\label{eq:odds}
\end{align}
where $\Log$ denotes the principal logarithm. In general $q_\pm$ are
complex and $q_++q_-=1$.

\begin{lemma}\label{lem:odds}
$H_\theta$ is analytic on $\D$, satisfies $H_\theta(0)=0$ and
$|\im H_\theta|<\pi$, and $H_{\theta+\pi}=-H_\theta$.
For some $\theta\in[0,\pi]$ both $q_\pm$ are positive.
\end{lemma}
\begin{proof}
Factor $G(tx,t\bar x)=a(1+u t)(1+v t)$ with $|u|,|v|\le |s|$. Then
\begin{align}
 \frac{G_+}{G_-}=\frac{1+u}{1-u}\frac{1+v}{1-v}.\label{eq:half}
\end{align}
Each factor has positive real part. Their product avoids the nonpositive
real axis, so the principal log is analytic. Replacing $x$ by $-x$
inverts the ratio. Thus $\im H_\theta$ has a zero, at which the ratio is
positive. Since the two $q$'s sum to one, both are positive.
\end{proof}

\paragraph{An example.}
Take $G(x,y)=(1+\ii x/2)(1+\ii y/4)$. With $x=1$, the two values
are $7/8\pm 3\ii/4$. The phases cancel in the sum. With $x=\ii$ we get
\begin{align*}
 G(\ii,-\ii)=5/8,\qquad G(-\ii,\ii)=9/8 .
\end{align*}
Choose the first value with probability $5/14$ and the second with
probability $9/14$. Dividing the chosen value by twice its probability
always gives $7/8$. With a slightly different choice of probabilities
the two possible outputs differ, but their mean is still $7/8$.

\subsection{The estimator}\label{sec:walk}

Suppose for now that we can predict $H_\theta(s)$ within $\eta$ at
every prefix and assignment. We use $\eta=c/\sqrt{M}$ for a sufficiently
small absolute constant $c>0$. Assume $M\ge1$.

\begin{algorithm}[Opening the first $j$ wires]\label{alg:walk}
Start at $(j,z)$ with weight one. Repeat until $j=0$.
\begin{enumerate}[leftmargin=*,itemsep=3pt]
 \item Bisect $[0,\pi]$ using the sign of the predicted imaginary part
 of $H_\theta(s)$. Stop when its absolute value is at most $2\eta$.
 Let $h$ be the real part of this prediction.
 \item Set $p_+=e^h/(1+e^h)$ and $p_-=1-p_+$. Round to positive dyadic
 probabilities summing to one, each within relative error $\eta$.
 \item Draw $\sigma\in\{+1,-1\}$ with probabilities $p_\pm$.
 Multiply the weight by $1/(2p_\sigma)$ and append
 $(\sigma e^{\ii\theta},\sigma e^{-\ii\theta})$ to the free coordinates
 on wire $j$. Decrease $j$ by one.
\end{enumerate}
Return the final weight times $F(sz_{\rm end})$.
\end{algorithm}

\begin{lemma}\label{lem:walk}
With accurate predictions the algorithm uses
$O(1+\log(1/(\nu\eta)))$ predictions per wire. Its output $X$, with
the terminal evaluation performed exactly, satisfies
\begin{align}
 \E X=P_j(s;z),\qquad
 \E\abs{X/P_j(s;z)-1}^2\le \exp(O(M\eta^2))-1.\label{eq:variance}
\end{align}
\end{lemma}
\begin{proof}
For each of the two coordinates a linear restriction of $G$ has its
root at distance at least $\nu$ from the unit circle. Hence
$|\partial_\theta H_\theta|\le4/\nu$. Test the endpoints first.
Unless we stop, the predicted signs are correct and opposite. After
$O(1+\log(1/(\nu\eta)))$ bisections the interval is too short for
both endpoints to have imaginary parts larger than $\eta$ in modulus
and opposite signs.

At the chosen point $H_\theta=h+\Delta$ with $|\Delta|\le4\eta$. Before rounding,
$q_-/p_-=(1+e^h)/(1+e^{h+\Delta})$ and $q_+/p_+=e^\Delta q_-/p_-$.
Consequently $q_\sigma/p_\sigma=1+O(\eta)$ even after rounding, uniformly
in $h$. This relative bound also holds for the less likely sign.

Write $P$ for the starting value. The actual values at successive
prefixes telescope to give
\begin{align}
 X/P=\prod_{\text{steps}}\frac{q_\sigma}{p_\sigma}.\label{eq:prod}
\end{align}
Conditional on the history and the current choice of $\theta,p$, the
next factor has mean one and second moment
\begin{align*}
 \sum_\sigma p_\sigma\abs{q_\sigma/p_\sigma}^2
 =1+\sum_\sigma p_\sigma\abs{q_\sigma/p_\sigma-1}^2
 \le 1+O(\eta^2).
\end{align*}
Iterating proves both assertions. In particular the estimate stays
unbiased even when the predictions are made adaptively.
\end{proof}

\subsection{Predicting the log ratio at a larger radius}\label{sec:predict}

We now explain how the recursion avoids branching at each wire. All
queries made while opening the wires at $s$ will be to contractions at
smaller moduli. We use complex values of $s$ even for a real target.

\begin{lemma}\label{lem:predict}
Let $r=|s|>0$, $R=\min(r,1/2)$ and $c_0=(r-R)/(1-rR)$. Set
\begin{align}
 r'=\frac{c_0+R^2}{1+c_0 R^2}.\label{eq:shrink}
\end{align}
We can predict $H_\theta(s)$ within $\eta$ using
$O(\log(2/\eta)(1+\log(1/\nu)))$ estimates of earlier contractions at
moduli at most $r'$, each of relative accuracy $\delta=c_1\eta^2$ for
a sufficiently small absolute $c_1>0$.
\end{lemma}
\begin{proof}
Keep the free coordinates fixed as we vary $s$. Put $\phi(z)=(s/r)(c_0+z)/(1+c_0z)$ and
$f(z)=H_\theta(\phi(z))=\sum_{\ell\ge0}a_\ell z^\ell$. The map $\phi$
preserves the disk and $\phi(R)=s$. Since $|\im f|<\pi$, we have
$|a_\ell|\le2\pi$ for every $\ell\ge1$. Indeed the $\ell$th Fourier
coefficient of $\im f(t e^{\ii u})$ is $a_\ell t^\ell/(2\ii)$.
Let $t$ tend to one.

Take the least positive integer $k$ with $R^k\le\eta/100$. For
$\omega=e^{2\pi\ii/k}$ predict $f(R)$ by
\begin{align}
 \sum_{\ell=0}^{k-1}R^{-\ell}
 \of{\frac1k\sum_{j=0}^{k-1}\omega^{-j\ell} f(R^2\omega^j)}.
 \label{eq:dft}
\end{align}
For exact values, the inner sum equals
$\sum_{u\ge0}a_{\ell+uk}R^{2(\ell+uk)}$.
The omitted Taylor tail and the terms with $u\ge1$ contribute at most
\begin{align*}
 \frac{2\pi}{1-R}\of{R^k+\frac{R^{2k}}{1-R^{2k}}}<\eta/3 .
\end{align*}
The sum of absolute weights is at most
$\sum_{\ell<k}R^{-\ell}\le2R^{1-k}<200/\eta$.
Thus $O(\delta)$ error in each value suffices. All the arguments
$\phi(R^2\omega^j)$ have modulus at most $r'$.

We need the correct branch of the log at those arguments. For
$w$ in the disk the same Fourier bound on a disk centered at $w$ gives
$|H_\theta'(w)|\le2\pi/(1-|w|)$. Follow the radius from zero to the
desired point, taking steps of length at most $(1-|w|)/32$ from $w$
and taking the full step until the last one. Each true change is less
than $1/2$. At each point use two relative estimates of $G_\pm$ to
compute a log ratio modulo $2\pi\ii$ within $O(\delta)$. Choose the
representative closest to the previous answer, starting from zero.
This fixes the correct branch at every step. The errors do not add
since the previous answer only selects the branch. There are
$O(1+\log(1/\nu))$ points per radius.
\end{proof}

\paragraph{How much does the radius decrease?}
For $r\le1/2$, $r'=r^2$. For $r\ge1/2$,
\begin{align*}
 \arctanh r-\arctanh r'=\arctanh(1/2)-\arctanh(1/4)>0 .
\end{align*}
Thus it takes $O(1+\log(1/\nu))$ levels to reach $1/2$, followed
by $O(1+\log\log(3+M))$ levels to reach $r\le\eta/100$.
There we predict zero directly, since
$|H_\theta(s)|\le 2\pi r/(1-r)$ by the same coefficient bound.

\begin{proof}[Proof of \cref{thm:contract}]
At a call of requested relative accuracy $\tau$, average
$O(\tau^{-2})$ independent runs of \cref{alg:walk}. Each run uses
\cref{lem:predict} at every step, or the zero prediction at the last
level. All recursive calls have accuracy $\delta=\Theta(1/M)$,
regardless of $\tau$. At prefix zero evaluate $F$ directly.

First analyze a procedure in which every inaccurate recursive answer
is silently replaced by its true value. By \cref{lem:walk} the
relative second moment of one run is bounded by a constant.
Chebyshev's inequality gives relative error at most $\tau/2$ with
probability at least $7/8$. If there are at most $A$ direct subcalls,
amplify each to failure probability $1/(16A)$ using independent
repetitions. Conditional on the past each new argument is fixed,
so the probability of any replacement is at most $1/16$.
This coupling avoids conditioning the walk on future successes.

For an internal call we have $O(M^2)$ runs of at most $M$ steps each.
Each step makes only a polynomial in $\log(2M/\nu)$ many direct
subcalls, including amplification. Thus the branching is polynomial
in $N$. Only the outermost call pays for $\xi^{-2}$ runs. Multiplying
over the levels gives \eqref{eq:time}. \Cref{app:precision} gives the
rounding and amplification details.
\end{proof}

\paragraph{Why we damp the variables.}
Nothing yet lets us set $s=1$. Even $1-xy$ is Lee--Yang and its
contraction is zero. For the Hamiltonians we will vary the damping
together with the imaginary-time step, so that we can recover the
undamped answer from evaluations strictly inside the disk.

\section{From contractions to partition functions}\label{sec:products}

Write $K=-H$ and $Z=Z(\beta)$. We call one step of our product $A(x)$. At $x=1/R$ we close $R$ copies of the
period into a trace. We use a different parameter $s$ for the
contraction in \cref{thm:contract}. At any one $R$ the gates are held
fixed throughout that recursion.

\begin{lemma}[Extrapolation]\label{lem:rich}
Let $A(0)=I$ and $A'(0)=\beta K$. Suppose $A(x)$ is analytic near
$|x|\le 1/S$, $S\ge1$, with an analytic
logarithm vanishing at zero, and
\begin{align}
 \norm{x^{-1}\log A(x)-\beta K}\le 1/2\qquad(0<|x|\le 1/S).\label{eq:rich}
\end{align}
For $k=O(\log(2/\eps))$ one can estimate $Z$ to relative error $\eps$
using $k$ relative estimates of
\begin{align}
 Q_R\defeq\tr A(1/R)^R,\qquad S\le R\le O(Sk^4),\label{eq:QR}
\end{align}
each to relative error $\eps/(32k)$.
\end{lemma}
\begin{proof}[Proof sketch]
The function $f(x)=\tr\exp(x^{-1}\log A(x))$ extends analytically to
$f(0)=Z$. We show $|f(x)|\le2Z$ on the disk. Interpolate at points $1/R_j$ near $j^2/N_0$ for a common $N_0$.
The absolute value of each interpolation weight at zero is at most four.
The Taylor tail is exponentially small in $k$. See \cref{app:rich}.
\end{proof}

This is Richardson extrapolation in the time step, as used in path
integral Monte Carlo~\cite{brualla2004}. The point of \cref{lem:rich} is
that we control the error relative to $Z$ even at low temperature.
We can remove the time discretization and the damping in the same
extrapolation.

\subsection{The full Suzuki--Fisher cone}\label{sec:spin}

List the nonzero local terms as $K_1,\ldots,K_m$, with
$\norm{K_j}\le w_j$, where $w_j=3J_e$ for an edge and
$w_j=|h_i^\alpha|$ for a field. Remove isolated qubits
and restore a factor of two for each. We assume $m>0$ and $B>0$,
since otherwise the answer is immediate. Define
\begin{align}
 A_*(x)&=G_1(x)\cdots G_m(x)G_m(x)\cdots G_1(x),&
 G_j(x)&=e^{\beta xK_j/2}.\label{eq:palindrome}
\end{align}
Let $d=\max_i\sum_{j:\,i\in\supp(K_j)}w_j$. For the damped period
$A(x)$ replace each $G_j$ by $D_j G_j D_j$, where $D_j$ applies
$\diag(1,s)$ on each site of the term and $s=1-x^2/m$.

\begin{lemma}\label{lem:spinprod}
Both $A_*$ and $A$ satisfy \cref{lem:rich} with
$S=C(1+B+\beta d\sqrt B)$ for a sufficiently large absolute $C$.
For positive $x=1/R$, every undamped gate $G_j(x)$ is Lee--Yang as a
tensor on its input and output bits.
\end{lemma}
\begin{proof}
For the first claim, the two products $A_*(x)$ and $e^{\beta xK}$
agree through second order by symmetry. In fact they agree on every
monomial for which the terms split into disjoint groups of size at
most two. A discrepancy therefore requires three occurrences with
one meeting both the others. This gives
\begin{align}
 \norm{A_*(x)-e^{\beta xK}}
 \le 4W d^2(\beta|x|)^3 e^{B|x|}.\label{eq:triple}
\end{align}
Damping costs $O(|x|^2)$ in operator norm. We give the counting and
logarithm estimates in \cref{app:rich}.

On an edge $e$, write the transverse part of $K_j$ as
$a_e\ket{01}\bra{10}+b_e\ket{00}\bra{11}$ plus its adjoint. With $C=C_e$,
\begin{align*}
 a_e&=C_{xx}+C_{yy}+\ii(C_{xy}-C_{yx}),&
 b_e&=C_{xx}-C_{yy}-\ii(C_{xy}+C_{yx}).
\end{align*}
Since $|a_e|^2+|b_e|^2=2\norm{C}_F^2$ and
$|a_e|^2-|b_e|^2=4\det C$, the singular values of $C$ give
$|a_e|+|b_e|=2\norm{C}_{\op}\le2J_e$.

For stability first consider $I+t K_j$ for small $t>0$. On an edge,
divide by $1+tJ_e$. The four-variable polynomial is
$P(z_1,z_2,z_3)+z_4 P^*(z_1,z_2,z_3)$, where
$P^*(z)=z_1z_2z_3\overline{P(1/\bar z)}$ with polynomial extension.
Here $P$ has constant one and three quadratic coefficients whose
moduli sum to
\begin{align*}
 (1-tJ_e+t|a_e|+t|b_e|)/(1+tJ_e)\le1.
\end{align*}
Hence $P$ is nonzero on the open tridisk and $|P^*/P|\le1$ there.
Indeed, for strict inequality apply the maximum modulus principle
in each variable, using equality of the moduli on the torus. Then
take a limit. This proves the edge claim.

For an $X$ or $Y$ field the same proof uses $P(z)=1+uz$ with
$|u|=t|h_i^\alpha|<1$. A $Z$ field gives
$(1+th_i^z)+(1-th_i^z)z_1z_2$. To obtain the exponential take a
limit of products of these Euler gates. Matrix multiplication
contracts wires. Contraction preserves the Lee--Yang property whenever
the result is nonzero as a polynomial, by applying the prefix argument
of \cref{sec:contraction} and taking $s\uparrow1$ by Hurwitz's theorem.
The products are invertible for small steps and their limit is
invertible, proving the claim.
\end{proof}

Let $F$ be the product of the $2mR$ undamped gate polynomials, with
separate variables for every occurrence. Pair outputs with the next
inputs, cyclically on each site. Scaling every variable by $s$ inserts
exactly the diagonal factors $D_j$. Thus
\begin{align*}
 P_M(s)=Q_R,\qquad M\le4mR,\qquad 1-s=1/(mR^2).
\end{align*}
The terminal evaluation is a product of constant-size evaluations.
After division by its constant term, a gate of arity $a$ has modulus
between $\nu^a$ and $2^a$ on inputs of modulus at most $1-\nu$.
This follows by factoring the restriction to a radial line. The
constant term is a diagonal entry of the gate, at least
$e^{-\beta w_j/(2R)}$. This verifies the evaluation hypothesis.

\subsection{Interacting fermions}\label{sec:ferm}

Here the polynomial $F$ need not factor over small sets of variables.
We use the auxiliary variables from the proof of the fermionic
Lee--Yang theorem~\cite[Eq.~(41)]{rayudu2026b}. Take $m\ge1$, $x=1/R$ and set
\begin{align}
 g_k&=\sqrt{x\beta U_k},&
 T_k&=I+g_k^2r_k s_k,&
 P&=e^{-x\beta H_0/2}T_1\cdots T_m .\label{eq:fermp}
\end{align}
Start with $\tr[(PP^\dagger)^R]$. Replace every $T_k$ by
\begin{align}
 L_{r_k}(y;g_k)L_{s_k}(z;g_k),\qquad
 L_q(y;g)=(1-y)I+g(1+y)q.\label{eq:aux}
\end{align}
For $T_k^\dagger$ use $s_k^\dagger,r_k^\dagger$ in this order.
Use fresh variables each time. This gives a multiaffine polynomial $F$
on $4mR$ variables.

\begin{lemma}\label{lem:gauss}
$F$ is Lee--Yang. For $R\ge1+B$, $F$ satisfies the evaluation
hypothesis of \cref{thm:contract} with the period data and $R$
included in the evaluator size.
\end{lemma}
\begin{proof}[Proof sketch]
On its two modes $q$ vanishes on the odd subspace and is a rank-one
nilpotent on the even subspace. In particular $q^2=0$, so
$L_q(y;g)=(1-y)\exp(g(1+y)q/(1-y))$. The trace is now Gaussian.
Its square is a determinant times known scalars. We use the
matrix inequality of Rayudu et al.~\cite{rayudu2026b} to exclude a zero,
first with a strictly positive number field and then by continuity
and Hurwitz's theorem. At the origin the trace is strictly positive.
This also fixes the sign of the square root by continuation.
\Cref{app:gauss} gives the matrices and the precision bound.
\end{proof}

\paragraph{Recovering the interaction.}
For $s\in(0,1)$ contract a damped auxiliary pair. Direct expansion gives
\begin{align}
 \frac{\LL_{yz}\of{L_{r_k}(sy;g_k)L_{s_k}(sz;g_k)}}{1+s^2}
 =T_k+\frac{1-s^2}{1+s^2}g_k(r_k+s_k).\label{eq:fermdamp}
\end{align}
Choose $(1-s^2)/(1+s^2)=x^{3/2}/m$. The right side is then
\begin{align*}
 \widetilde T_k(x)=I+x\beta U_k r_k s_k+
                 x^2\frac{\sqrt{\beta U_k}}{m}(r_k+s_k).
\end{align*}
The factor $x^{3/2}$ is chosen so the unwanted terms start at order
$x^2$ and the whole expression is analytic in $x$. Replace $T_k$ by
$\widetilde T_k$ in \eqref{eq:fermp}, and use the reversed adjoint
product for the other half, conjugating the coefficients only.
Denote the resulting period by $A(x)$. We have
\begin{align}
 Q_R=(1+s^2)^{-2mR}P_{2mR}(s).\label{eq:fermtrace}
\end{align}
In particular no physical number field occurs in the algorithm.

\begin{lemma}\label{lem:fermprod}
The fermionic period satisfies \cref{lem:rich} with $S=C(1+B)^2$.
\end{lemma}
\begin{proof}
Its linear term is $-x\beta H$. The two exponential factors and all
linear increments have total first-order norm bound $B|x|$. The
quadratic increments have total norm at most
$4|x|^2\sum_k\sqrt{\beta U_k}/m\le4|x|^2\sqrt B$.
Majorizing the product by $\exp(B|x|+4|x|^2\sqrt B)$ gives
$A(x)=I-x\beta H+O((1+B)^2|x|^2)$ in operator norm on the stated
disk. The logarithm series gives the same remainder after removing
the identity. Increasing $C$ proves \eqref{eq:rich}.
\end{proof}

\subsection{The two quasi-polynomial bounds}\label{sec:qpproof}

\begin{proof}[Proof of the partition function bounds in \cref{thm:sf,thm:ferm}]
For spins use the contraction in \cref{sec:spin} and \cref{lem:spinprod}.
For fermions use \cref{sec:ferm} and \cref{lem:gauss,lem:fermprod}.
The case $m=0$ in \eqref{eq:fermion} is just the Gaussian trace.
Otherwise for both families $M$ and $(1-s)^{-1}$ at the extrapolation
nodes are polynomial in $L,1+B,\log(2/\eps)$. For fermions this uses
$1-s\ge x^{3/2}/(2m)$. Run \cref{thm:contract} at each node and amplify
to total failure probability at most $1/4$, taking real parts.
By \cref{lem:rich} the bit cost is at most
\begin{align}
 \eps^{-2}\exp\of{O\of{\log^2(2+L+B+\log(2/\eps))}}.\label{eq:qp}
\end{align}
To separate the dependence on the accuracy, put $u=2+L+B$ and
$v=\log(2/\eps)$. Then
\begin{align*}
 \log^2(u+v)\le 2\log^2 u+2\log^2(1+v).
\end{align*}
Since $\log^2(1+v)=o(v)$, the cost in \eqref{eq:qp} is at most
$Q(L+B)\eps^{-2-o(1)}$ as $\eps\to0$. The quadratic dependence
comes from averaging the walks at the outermost call. Inside the
recursion the required precision depends only on the network size.
\end{proof}

\paragraph{Where the quasi-polynomial cost remains.}
In the general case the phase on one wire can depend on all the
earlier signs. By \cref{lem:walk} a polynomial-time algorithm for the
intermediate log ratios at the target radius would remove the
recursion and give a polynomial-time algorithm for both families.

\subsection{Ground energy for all three families}\label{sec:energy}

\begin{proof}[Proof of the ground energy bounds in \cref{thm:sf,thm:ferm}]
For $W>0$ take $\beta=4(n+1)/(\eps W)$ and estimate $Z$ to relative
error $1/4$. Since the dimension is $2^n$,
\begin{align}
 E_0-\frac{n\log 2}{\beta}
 \le -\frac{\log Z}{\beta}\le E_0.\label{eq:energy}
\end{align}
The additional error from the estimate of $\log Z$ is at most
$1/\beta$. The total error is at most $(n\log 2+1)/\beta<\eps W$.
Substituting $B=4(n+1)/\eps$ at constant relative accuracy in
\eqref{eq:qp} and using $n\le L$ gives $Q(L+1/\eps)$. If $W=0$ the energy is known.
\end{proof}

The same reduction gives a polynomial-time algorithm for the ground
energy whenever we can estimate the partition function in polynomial
time in $L$ and $1+B$ at constant accuracy. We use it for real
fermions in \cref{sec:realproof}. For XYZ we give a faster algorithm
in \cref{app:direct}.

\section{A polynomial-time algorithm for XYZ}\label{sec:xyz}

We now prove \cref{thm:xyz}. Apply a Hadamard to every qubit
of \eqref{eq:xyz}. The reward becomes
\begin{align}
 K=\sum_{e=ij}(J_eX_iX_j+U_eY_iY_j+V_eZ_iZ_j)
       +\sum_i(g_i X_i+h_i Z_i),\qquad g_i\ge0 .\label{eq:rotate}
\end{align}
Replace every $g_iX_i$ by $g_i X_iX_a$ on a common extra qubit $a$,
if needed. In the two $X_a$ sectors the Hamiltonians are related by
conjugation by $\prod_i Z_i$. Thus we divide the final trace by two.
This also holds for the ordered products. The lifted field retains
weight $g_i=h_i^z$, so the maximum incident weight is precisely $d$
in \cref{thm:xyz}. We use $n'$ for the number of sites after removing
isolated sites and adding the auxiliary site.

\paragraph{The gates.}
We will use the undamped product $A_*$ of \eqref{eq:palindrome}.
To see the connection to \cref{alg:walk}, if $F_v$ are the gate
polynomials, then the contraction is
\begin{align*}
 2^{-M}\sum_{\sigma\in\{\pm1\}^M}\prod_v F_v(\sigma_{\partial v}).
\end{align*}
This follows by using $x=1$ on every wire. For an $a$-bit gate,
$2^{-a/2}F_v((-1)^{b_1},\ldots,(-1)^{b_a})$ is its entry after the
Hadamard change of basis. We can therefore sample the signs in the
rotated basis. Zero entries at the boundary are allowed.

At inverse temperature $\gamma$ write $u=\gamma/(2R)$.
An edge gate in this basis has diagonal and off-diagonal entries
$(a_+,b_+)$ on the even block and $(a_-,b_-)$ on the odd block, with
\begin{align}
 a_\pm=e^{\pm u V_e}\cosh(u(J_e\mp U_e)),\qquad
 b_\pm=e^{\pm u V_e}\sinh(u(J_e\mp U_e)).\label{eq:gate}
\end{align}
Every entry is nonnegative and every supported string has even
parity. Each of $a_+,b_+,a_-,b_-$ is at most the sum of the other
three. Indeed $a_\pm\ge b_\pm$, and $a_\pm-b_\pm\le a_\mp+b_\mp$
follows from $\pm V_e\le J_e$.
The lifted fields are special cases of these gates and the remaining
one-site gates are diagonal.

\subsection{The two-defect walk}\label{sec:chain}

For the moment fix $R$ and $\gamma$. A configuration assigns a bit to
each end of every wire. Its weight $\mu$ is the product of the indicated
gate entries. A wire with unequal bits is a \emph{defect}. Let
$\Om_i$ consist of the positive-weight configurations with $i$ defects.
Write $Z_i=\sum_{\Om_i}\mu$ and $\rho=Z_2/Z_0$.
The desired trace at this temperature is $Z_0$.

\begin{lemma}\label{lem:rho}
For $R\ge S$ and $0\le\gamma\le\beta$ we have $\rho\le4\binom M2$.
\end{lemma}
\begin{proof}
A defect on a specified wire inserts a Pauli $X$ in the trace.
Move each of the two insertions to the beginning of its period,
preserving their order. Each becomes $P X_iP^{-1}$ for a partial
product $P$ of that period. Its norm is at most
$e^{2B/R}\le2$. The period $A_*$ at $\gamma$ is positive definite by
its reversed order. Schatten H\"older with exponent $R$ on each
period and infinity on the two insertions bounds the trace by
$4\norm{A_*}_R^R=4Z_0$. Sum over the choices of two wires.
\end{proof}

\begin{algorithm}[One return step]\label{alg:return}
Work on $\Om=\Om_0\cup\Om_2$. Set $D=3M^2$,
$\lambda(x)=\mu(x)$ on $\Om_0$ and $\lambda(x)=\mu(x)/D$ on $\Om_2$.
For distinct $x,y\in\Om$ differing on two ports of one gate use
\begin{align}
 P(x,y)=\frac{\min\{\mu(x),\mu(y)\}}{64D\lambda(x)} .\label{eq:chain}
\end{align}
All remaining probability is assigned to holding. Starting at a perfect
configuration $x\in\Om_0$, run until the first positive time at which
the configuration is perfect. Return this configuration, even if it is $x$.
\end{algorithm}

There are at most $3M$ pairs of ports in common gates. At a defective
state a legal move must touch one of the four endpoints of the two
defects. This leaves at most twelve choices. Thus the walk is lazy
and reversible with weights $\lambda$. On a perfect state sample a
uniform pair from the fixed list and multiply the transition probability
in \eqref{eq:chain} by the list length for acceptance. On a defective
state enumerate the at most twelve candidates, removing duplicates.
An elementary step only changes one gate.

\begin{lemma}[Variance on perfect configurations]\label{lem:flow}
For any real $f$ on $\Om$ with $\sum_{x\in\Om_0}\mu(x)f(x)=0$,
\begin{align}
 \sum_{x\in\Om_0}\mu(x)f(x)^2
 &\le2(M+4\rho)\DD(f),\label{eq:flow}\\
 \DD(f)&\defeq\sum_{\{x,y\}:x\sim y}\min(\mu(x),\mu(y))(f(x)-f(y))^2,\notag
\end{align}
where $x\sim y$ means that \eqref{eq:chain} allows the move.
More generally, suppose $\mu(u)=|A(u)|^2$ on $2M$ ports and $A$
satisfies the matchgate identities \eqref{eq:mgi} in wire order.
Then the same inequality holds with $x\sim y$ whenever $x,y\in\Om$
differ on exactly two ports.
\end{lemma}
\begin{proof}[Proof sketch]
Give each gate entry a complex amplitude whose modulus squared is
that entry. The four inequalities following \eqref{eq:gate} allow us
to choose the phases to satisfy a matchgate identity. The identity
balances signed amounts at the neighbors of a string with one defect.
We choose the amounts so that they cancel at every configuration with
two defects and sum to a multiple of $\mu(x)f(x)$ at each perfect one.
Cauchy--Schwarz bounds the cost of this flow. The construction in
\cref{app:flow} uses the amplitudes only in the proof.
\end{proof}

\begin{lemma}\label{lem:trace}
The return chain is reversible for $\pi_0=\mu/Z_0$ on $\Om_0$,
has relaxation time $O(M^4)$, and uses at most two elementary steps
in expectation from stationarity.
\end{lemma}
\begin{proof}
Restrict to components meeting $\Om_0$. Reversing excursions gives
reversibility. Let $\widehat P$ be the transition matrix on returns
and extend $f$ on $\Om_0$ by its expected value at the first hit of
$\Om_0$. Set the extension $\widetilde f$ to zero on discarded components.
Then $(I-P)\widetilde f$ vanishes off $\Om_0$ and equals $(I-\widehat P)f$ on $\Om_0$. Hence
\begin{align*}
 \ip{f}{(I-\widehat P)f}_{\pi_0}
 =\frac{\DD(\widetilde f)}{64 D Z_0}.
\end{align*}
Apply \cref{lem:flow} to the extension after subtracting the perfect
mean. This proves the gap bound and irreducibility on $\Om_0$.
The return chain inherits laziness. The expected return time from
$\pi_0$ is the total $\lambda$-mass of the retained components divided
by $Z_0$, at most $1+\rho/D\le2$, by the return-time formula.
\end{proof}

\subsection{Counting by changing the temperature}\label{sec:anneal}

Let $Q(\gamma)$ be the perfect partition sum, so $Q(0)=2^{n'}$.
Use weights $w_\gamma(x)=e^{\gamma W}\mu_\gamma(x)$ on perfect
configurations, with sum $Z^+_\gamma=e^{\gamma W}Q(\gamma)$
and law $\pi_\gamma$. Distribute the shift among gates using their
norm bounds. By \eqref{eq:gate} every shifted entry has a power series
in $\gamma$ with nonnegative coefficients. Thus $\log w_{e^t}(x)$ is
convex and nondecreasing in $t$ on the positive support.

\begin{algorithm}[Estimating one trace]\label{alg:count}
Given relative tolerance $\tau$, let $h=c\tau^2/(1+B)$ for a small
absolute constant $c$. Use temperatures
\begin{align*}
 \gamma_0=0,\qquad
 \gamma_i=\beta e^{-(l-i)h}\quad(1\le i\le l),
\end{align*}
where $l$ is the least positive integer with $\gamma_1 W\le c\tau^2$.
Start with independent uniform bits on the sites, constant along each
line. For $i=1,\ldots,l$, run $O(M^4\log(2l/\tau))$ return steps at
$\gamma_i$, starting at the previous configuration. Call the result $X_i$.
Return
\begin{align}
 \widehat Q=2^{n'} e^{-\beta W}
       \prod_{i=1}^l\frac{w_{\gamma_i}(X_i)}{w_{\gamma_{i-1}}(X_i)}.
 \label{eq:anneal}
\end{align}
Report failure on a zero denominator or when the total elementary
step budget in \cref{app:anneal} is exceeded.
\end{algorithm}

\begin{lemma}\label{lem:count}
\Cref{alg:count} estimates $Q(\beta)$ to relative error $\tau$ with
probability at least $3/4$ in $\tO(M^4(1+B)/\tau^2)$ operations.
\end{lemma}
\begin{proof}[Proof sketch]
Consider the reciprocal of \eqref{eq:anneal}. At stationarity the mean
of each backward weight ratio is the corresponding ratio of partition
sums. Log convexity bounds the second moment by a second difference of
$\log Z^+_{e^t}$. Summing over temperatures telescopes, giving total
relative variance $O(h(1+B))$ for independent samples. In
\cref{app:anneal} we control the first two moments for the actual
trajectory by the relaxation bound of \cref{lem:trace}. This also
controls the time spent making excursions.
\end{proof}

\subsection{Running time for XYZ}\label{sec:xyzproof}

\begin{proof}[Proof of \cref{thm:xyz}]
Use \cref{lem:rich,lem:spinprod} on $A_*$ and \cref{alg:count} at
each node. There are $M\le4mR$ wires and $R=O(S\log^4(2/\eps))$.
Amplify each call to failure probability at most $1/(4k)$. The number
of calls and the losses in precision cost only logarithmic factors in
\eqref{eq:xyztime}. For bounded couplings $m,W=O(n^2)$, $d=O(n)$ and
$S=O(n^2\beta^{3/2})$ for $\beta\ge1$. Substitution gives the claimed
bound. The bit cost is polynomial in $L,1+B,1/\eps$ by
\cref{app:anneal,app:rich}, since $d\le W$.

The thermal reduction in \eqref{eq:energy} uses every local term in
every period. For error $\eps W$ we can instead sample
$O(n/\eps^2)$ terms in total. \Cref{prop:direct} estimates the log
growth of a single random product of these terms between two copies
of $\ket{+}^{\otimes n}$. As shown in \cref{app:direct}, the same return chain gives an operation
bound of $\tO(m+n^5\eps^{-13})$. We can take the better of this and
the first bound in \eqref{eq:xyztime} at $B=4(n+1)/\eps$ and constant
relative precision.
\end{proof}

\section{A polynomial-time algorithm for real fermions}\label{sec:realferm}

We now prove \cref{thm:realferm}. The walk is similar to the one in
\cref{sec:chain}, but there is no local change of spin basis.
Instead we expand the imaginary-time product and show that the
weight of each term is the squared modulus of a Pfaffian, up to
nonnegative scalar factors. It is important that this also holds
for the weights on configurations with two defects.

\subsection{Two conjugate families of linear forms}\label{sec:forms}

Put $c_j=(a_j+\ii a_j^\dagger)/\sqrt2$ and
$d_j=(a_j-\ii a_j^\dagger)/\sqrt2$. Extend $c,d$ linearly in
their arguments, without conjugating coefficients. We have
\begin{align*}
 \{c_i,c_j\}=\ii\delta_{ij},\quad
 \{d_i,d_j\}=-\ii\delta_{ij},\quad \{c_i,d_j\}=0 .
\end{align*}
For real $v,w$ we have
\begin{align}
 q^\sigma_{v,w}
 &=\tfrac\ii2 c(v+\ii\sigma w)d(v-\ii\sigma w),&
 \tfrac12\|v\|^2 I-n(v)&=\ii c(v)d(v),\notag\\
 -(a_i^\dagger a_j^\dagger+a_j a_i)&=c_i c_j+d_i d_j\qquad(i<j).
 \label{eq:sectors}
\end{align}
For the first identity, put $b=a(v)-\sigma a(w)^\dagger$ and
$f=a(v)^\dagger+\sigma a(w)$. Then $b^2=f^2=\{b,f\}=0$,
$bf=2q^\sigma_{v,w}$ and
$\sqrt2 c(v+\ii\sigma w)=b+\ii f$,
$\sqrt2 d(v-\ii\sigma w)=b-\ii f$.
In particular $q^\dagger$ has the same form with the opposite sign.

Write $A=\sum_b \lambda_b v_bv_b^\top$, with $\lambda_b>0$
and possibly unnormalized real rational $v_b$. Symmetric rational
elimination supplies this decomposition with polynomial bit length
by the minor formulas for Schur complements. A zero diagonal of a
positive semidefinite residual has a zero row.
In particular $\sum_b\lambda_b\norm{v_b}^2=\tr A$. Let $G_b=\ii c(v_b)d(v_b)$. We work with
\begin{align*}
 K=-H+\tfrac12(\tr A)I
 =\sum_{i<j}D_{ij}(c_i c_j+d_i d_j)
    +\sum_b\lambda_b G_b+\sum_k U_k(r_k s_k+s_k^\dagger r_k^\dagger).
\end{align*}

\paragraph{A rational product.}
We may assume $B>0$ and omit zero terms. Write $t=\beta x$.
For $0\le\gamma\le1$ take $P_\gamma(x)$ to be the product, in a
fixed order, of the factors
\begin{align}
 &(I+tD_{ij}c_i c_j/2)(I+tD_{ij}d_i d_j/2),\qquad
 I+\gamma t\lambda_b G_b/2,\qquad I+\gamma tU_k r_k s_k .
 \label{eq:realfactors}
\end{align}
Here $\gamma$ is an activity. We keep the pairing factors fixed as
we vary $\gamma$, so at $\gamma=0$ only the pairing factors remain. Put $L_\gamma(x)=P_\gamma(x)P_\gamma(\bar x)^\dagger$,
so $L_\gamma$ is analytic in $x$. At $x=1/R$ write
\begin{align}
 \mathcal Z_R(\gamma)=2^{-n}\tr L_\gamma(1/R)^R .\label{eq:realmass}
\end{align}

\begin{lemma}\label{lem:realprod}
$L_1$ satisfies \cref{lem:rich} for the shifted $K$ above with
$S=C(1+B)^2$. For $R\ge S$ and $0\le\gamma\le1$,
\begin{align}
 \tfrac12 I\preceq L_\gamma(1/R)\preceq 2I,\qquad
 \abs{\frac{d}{d\gamma}\log\mathcal Z_R(\gamma)}=O(B).
 \label{eq:realactivity}
\end{align}
\end{lemma}
\begin{proof}
Since $c_i^\dagger=-\ii c_i$, $d_i^\dagger=\ii d_i$ and the two
bilinears commute, the two pairing factors together are self-adjoint
at real $x$. Thus $L_1(0)=I$ and $L_1'(0)=\beta K$.
We have $\norm{c_i c_j}=\norm{d_i d_j}=1/2$ for $i\ne j$,
$\norm{G_b}=\norm{v_b}^2/2$ and $\norm{q}=1$.
The sum of the norms of the increments in a period, including the
reversed half, is at most $2B|x|$. By expanding the product,
\begin{align*}
 \norm{L_\gamma(x)-I}&\le e^{2B|x|}-1,\qquad
 \norm{L_1(x)-I-x\beta K}\le e^{2B|x|}-1-2B|x|.
\end{align*}
For $|x|\le1/S$ the first bound is less than $1/2$, and the
logarithm series gives $\norm{x^{-1}\log L_1(x)-\beta K}=O(B^2|x|)$.
This proves the extrapolation claim for sufficiently large $C$.

At $x=1/R$ positivity and the first bound give the claimed operator
inequalities. Differentiating one factor at a time gives
$\norm{\partial_\gamma L_\gamma}\le (2B/R)e^{2B/R}$. By cyclicity,
\begin{align*}
 \abs{\partial_\gamma\log\mathcal Z_R(\gamma)}
 &\le R\norm{\partial_\gamma L_\gamma}
       \frac{\tr L_\gamma^{R-1}}{\tr L_\gamma^R}
 \le 2R\norm{\partial_\gamma L_\gamma}.
\end{align*}
\end{proof}

\subsection{Pfaffian weights}\label{sec:pf}

Fix $x=1/R$ at one of the extrapolation nodes. Expand the hopping
and interaction factors in $\mathcal Z_R(\gamma)$.
Each occurrence of $I+\gamma t U_k r_k s_k$ gives a wire
whose ports, in order, insert $r_k,s_k$ when occupied.
Use $s_k^\dagger,r_k^\dagger$ for the reversed occurrence.
Each occurrence of $I+\gamma t\lambda_b G_b/2$ also gives a
wire, one of whose ports inserts $G_b$. Its other port goes
to an auxiliary tensor. Write $M$ for the number of wires.
A wire without a defect has equal occupation bits at its two ports.
The empty wire inserts the identity. We specify weights for every
port string, including those with unequal bits.

On the physical side let $S$ be the occupied ports. Keep the
pairing factors and insert the operators on $S$ in product order.
Denote the normalized trace by $T(S)$, before the activity and
coupling constants are included.
Each insertion is $\ii h_l c(u_l)d(\bar u_l)$, with $h_l=1/2$
for an interaction port and $h_l=1$ for a hopping port.

\begin{lemma}\label{lem:realpf}
There is a complex skew-symmetric matrix $K_*$ on the physical
ports, computable in polynomial time, such that
\begin{align}
 T(S)=T(\varnothing)\of{\prod_{l\in S}h_l}
 |\operatorname{Pf}K_*[S]|^2 . \label{eq:realpf}
\end{align}
Here $K_*[S]$ is the principal submatrix on $S$. We take the
Pfaffian to be zero in odd dimension and one in dimension zero.
\end{lemma}
\begin{proof}
For an ordered list of linear forms the normalized trace of
their product obeys Wick's rule with upper-triangular entries equal
to half the anticommutators. In even degree this follows by
commuting the first form to the end and using trace cyclicity,
which gives exactly the Pfaffian expansion. Odd traces vanish by
fermion parity. The mixed anticommutators of $c$ and $d$ vanish.
Moving all $d$'s to the right contributes
$(-1)^{|S|(|S|-1)/2}$, since the pairing factors have even degree.
The resulting two traces are conjugate. For odd $|S|$ they vanish
and for even $|S|$ the reordering sign cancels $\ii^{|S|}$.

For the $c$ trace make a list in product order with one vector
$u_l$ per physical port and two adjacent vectors
$(tD_{ij}\mathbf e_i/2,\mathbf e_j)$ per pairing factor.
Form a skew matrix $B_*$ with upper entries
$\ii u^\top v/2$ for the corresponding ordered vectors.
Add one to the upper entry on each adjacent pairing block, adjusting
the lower entry by antisymmetry. The Pfaffian retaining $S$ and
all pairing blocks equals the $c$ trace by expansion in these added
ones. Selecting an added one deletes the two adjacent rows with
positive sign and represents the identity at that factor.

Move the pairing blocks first, which costs no signs. Their principal
block $B_0$ is nonsingular since
$|\operatorname{Pf}B_0|^2=T(\varnothing)=\mathcal Z_R(0)>0$.
The Pfaffian Schur complement identity gives \eqref{eq:realpf}
with $K_*$ the Schur complement of $B_0$ in $B_*$.
Indeed, block triangular elimination by congruence has determinant
one and commutes with restriction to $S$ in the second block.
All matrices here have polynomial size and rational real and
imaginary parts of polynomial bit length. Exact Pfaffians can
also be obtained by eliminating nonsingular two-by-two pivots,
with intermediate entries bounded in bit length by ratios of minors.
\end{proof}

Give the first port on each interaction wire a weight $\gamma tU_k$
when occupied, its other port weight one, and the physical hopping
port weight $\gamma t\lambda_b/2$ when occupied. All empty port
weights are one. The auxiliary tensor on the remaining hopping ports
is the indicator of even parity. Let $\mu_\gamma$ be the product
of these local weights, the auxiliary tensor and $T(S)$.
By \eqref{eq:realpf} it is nonnegative on \emph{every} port string.

For use in the mixing proof, order the ports in consecutive wire
pairs. There is a skew matrix $\mathcal B_\gamma$ on all $2M$ ports
such that
\begin{align}
 \mu_\gamma(u)=\mathcal Z_R(0)
 \abs{\operatorname{Pf}\mathcal B_\gamma[\supp u]}^2 .
 \label{eq:paired}
\end{align}
Indeed, the even parity indicator is the squared Pfaffian of the
corresponding principal submatrix of the skew matrix with all
strictly upper triangular entries one, by expansion along the first
row. Take its direct sum with $K_*$ and scale each row and corresponding
column by the square root of its occupied port weight, including
$h_l$ on the physical ports. Permuting the indices only changes
Pfaffian signs. We use \eqref{eq:realpf} to evaluate the weights,
so the algorithm never needs these square roots.

On perfect strings the auxiliary indicator never discards a
nonzero term, since each interaction has two physical ports and
$|S|$ must be even. Thus
\begin{align}
 \sum_{u\in\Om_0}\mu_\gamma(u)=\mathcal Z_R(\gamma).
 \label{eq:perfectpf}
\end{align}
For $M=0$ this is just the trace of the pairing factors. We use
$Z_i$ and $\rho$ as in \cref{sec:chain}, now with weights $\mu_\gamma$.

\subsection{The two-defect walk for fermions}\label{sec:pfwalk}

\begin{lemma}\label{lem:pfrho}
For the weights in \eqref{eq:paired} and $R\ge C(1+B)^2$ as in
\cref{lem:realprod}, we have $\rho=Z_2/Z_0\le100\binom M2$
at every activity $\gamma\in[0,1]$.
\end{lemma}
\begin{proof}
Fix two distinct wires as defects. Again the auxiliary parity
is automatic for nonzero terms since an even number of unequal
pairs preserves total parity. Summing $\mu_\gamma$ on these
strings gives the same trace as $\mathcal Z_R(\gamma)$ except that on each
defective interaction wire its factor becomes
$\gamma tU_k r_k+s_k$, or the corresponding reversed expression.
A defective hopping wire has the original factor, as its auxiliary
port simply takes the opposite bit.
Each changed factor has norm at most two. Thus a modified period
has norm at most $4e^{2tW}\le 5$ and at most two periods change.
Use Schatten H\"older on the product of $R$ periods, with exponent
$R$ for each. The Schatten $R$-norm of a modified period is at most
$5\cdot 2^{n/R}$, whereas $\|L_\gamma\|_R\ge 2^{n/R}/2$.
The mass on the specified defects is therefore at most $100\mathcal Z_R(\gamma)$.
Summing over pairs proves the claim.
\end{proof}

\begin{algorithm}[One return step for real fermions]\label{alg:pfwalk}
Start in $\Om_0$ and use $\Om=\Om_0\cup\Om_2$ as in \cref{alg:return}.
Set $D_*=100M^2$ and $\lambda(u)=\mu_\gamma(u)$ on $\Om_0$,
$\lambda(u)=\mu_\gamma(u)/D_*$ on $\Om_2$. For $u,v\in\Om$ differing
at any two ports, use
\begin{align}
 P(u,v)=\frac{\min\{\mu_\gamma(u),\mu_\gamma(v)\}}
                    {64 M D_*\,\lambda(u)} .\label{eq:pfwalk}
\end{align}
Hold with the remaining probability and stop at the first positive
return time to $\Om_0$.
\end{algorithm}

\begin{lemma}\label{lem:pfreturn}
For $M\ge1$ the return chain of \cref{alg:pfwalk} is lazy and
reversible for $\mu_\gamma/\mathcal Z_R(\gamma)$ on $\Om_0$.
Its relaxation time is $O(M^5)$ and its expected return time from
stationarity is at most two elementary steps.
\end{lemma}
\begin{proof}
At a perfect string there are fewer than $2M^2$ proposals.
At a defective string we must touch one of the four defective
endpoints or flip both ports of a single wire. This gives at most
$9M$ proposals, which accounts for the extra $M$ in the denominator
of \eqref{eq:pfwalk}. Thus $P$ is lazy, and it is reversible for
$\lambda$. Choose uniformly from the list of candidate pairs,
reject if the new string is outside $\Om$, and otherwise accept with
probability \eqref{eq:pfwalk} times the list length.

The amplitudes from \eqref{eq:paired} satisfy the matchgate identities
by \cref{lem:pfmgi}. Thus \cref{lem:flow} applies with all two-port
flips. The harmonic extension in the proof of \cref{lem:trace} now
gives relaxation time at most $64 M D_* \cdot 2(M+4\rho)=O(M^5)$
and expected return time at most $1+\rho/D_*\le2$, by \cref{lem:pfrho}.
\end{proof}

\subsection{Counting and running time for real fermions}\label{sec:realproof}

\begin{proof}[Proof of \cref{thm:realferm} for real input data]
On perfect strings $\mu_\gamma(u)=\gamma^{k(u)}\mu_1(u)$, where
$k(u)$ counts the occupied wires. At zero the only supported perfect
string is empty, with known weight $\mathcal Z_R(0)$. For $M=0$ we are done. Otherwise use \cref{alg:count} with
activity in place of inverse temperature.

More precisely, for tolerance $\tau$ take $a=c\tau^2/(1+B)$ with
a sufficiently small rational constant $c$. Put $\gamma_0=0$ and
$\gamma_i=(1+a)^{i-l}$ for $1\le i\le l$, taking $l$ least such
that $\gamma_1\le a$. Starting at the empty string, take
$b=O(M^5\log(2l/\tau))$ return steps of \cref{alg:pfwalk} at
each activity, continuing from the preceding string. If $X_i$ is
the string obtained at $\gamma_i$, return
\begin{align*}
 \mathcal Z_R(0)\prod_{i=1}^l
 \frac{\mu_{\gamma_i}(X_i)}{\mu_{\gamma_{i-1}}(X_i)} .
\end{align*}
As in \cref{alg:count}, report failure on a zero denominator or
after $256bl$ elementary steps in total.

We check the hypotheses used in \cref{app:anneal}. Each perfect
weight is a monomial with nonnegative coefficient, so its logarithm
is affine in $\log\gamma$ on the positive support. For
$F(s)=\log\mathcal Z_R(e^s)$, \cref{lem:realprod} gives
\begin{align*}
 \log\frac{\mathcal Z_R(\gamma_1)}{\mathcal Z_R(0)}
 \le O(Ba),\qquad 0\le F'(s)\le O(B)\qquad(s\le0).
\end{align*}
Thus the first jump and each subsequent increment of $F$ are
$O(c\tau^2)$, since the log spacing is $\log(1+a)\le a$.
The second differences telescope exactly as in \eqref{eq:indep}.
The bounds for a dependent trajectory and the excursion cap now
follow from \cref{lem:pfreturn} in place of \cref{lem:trace}.
This gives relative error $\tau$ with probability at least $3/4$
using $\tO(M^5(1+B)/\tau^2)$ elementary steps.

Let $N=(n^2+m)R$. The matrix $B_*$ in the proof of \cref{lem:realpf}
has dimension $O(N)$. Forming its entries, computing $\mathcal Z_R(0)$
and taking its Schur complement cost $O(N^3)$ arithmetic operations.
The number of wires is $M=2R(m+\operatorname{rank} A)\le2R(n+m)$
after omitting zero terms. One proposal needs only one new Pfaffian of
order at most $2M$, at cost $O(M^3)$, including the cost of listing
candidate pairs. Thus one trace estimate costs
\begin{align}
 \tO\of{N^3+M^8(1+B)/\tau^2}.\label{eq:pfwork}
\end{align}
For $M=0$ only the first term is needed.

Apply \cref{lem:rich,lem:realprod} with $k=O(\log(2/\eps))$,
$R=O((1+B)^2 k^4)$ and $\tau=\eps/(32k)$. Amplify to failure
probability at most $1/(4k)$ at each node. Extrapolating
$\mathcal Z_R(1)$ gives $2^{-n}\tr e^{\beta K}$ to the desired
relative accuracy. Multiply by $2^n e^{-\beta\tr A/2}$ to restore
$Z(\beta)$. Substitution in \eqref{eq:pfwork} gives the first
bound of \eqref{eq:realtime}, since $n^2+m\le(n+m)^2$.

All activities are rational with polynomial bit length. We can test
the support exactly by \cref{lem:realpf}. As in \cref{app:anneal},
round each elementary transition to total variation error at most
$1/(32\cdot256bl)$. Compute the product of the activity ratios exactly and store the
scalar exponential with a binary exponent to relative precision
$\eps/32$, using the rounding allowance in \cref{app:rich}.
This gives the claimed polynomial bit cost.

\par\Needspace{3\baselineskip}
\phantomsection\label{sec:realenergy}
For the ground energy bound in \eqref{eq:realtime}, use \cref{sec:energy}
with $B=4(n+1)/\eps$ and constant relative accuracy in the first bound.
The case of a hidden real basis is proved in \cref{app:basis}.
\end{proof}

\Needspace{6\baselineskip}
\pdfbookmark[1]{References}{references}
\printbibliography

@article{asano1970,
  title = {Theorems on the {{Partition Functions}} of the {{Heisenberg Ferromagnets}}},
  author = {Asano, Taro},
  year = 1970,
  month = aug,
  journal = {Journal of the Physical Society of Japan},
  volume = {29},
  number = {2},
  pages = {350--359},
  publisher = {The Physical Society of Japan},
  issn = {0031-9015},
  doi = {10.1143/JPSJ.29.350}
}

@misc{bravyi2016,
  author = {Bravyi, Sergey and Gosset, David},
  title = {Polynomial-time classical simulation of quantum ferromagnets},
  year = {2016},
  howpublished = {\href{https://arxiv.org/abs/1612.05602}{arXiv:1612.05602}}
}

@misc{brualla2004,
  author = {Brualla, L. and Sakkos, K. and Boronat, J. and Casulleras, J.},
  title = {Higher order and infinite {Trotter}-number extrapolations in path integral {Monte Carlo}},
  year = {2004},
  howpublished = {\href{https://arxiv.org/abs/cond-mat/0404493}{arXiv:cond-mat/0404493}}
}

@book{barvinok2016,
  title = {Combinatorics and {{Complexity}} of {{Partition Functions}}},
  author = {Barvinok, Alexander},
  year = 2016,
  series = {Algorithms and {{Combinatorics}}},
  volume = {30},
  publisher = {Springer International Publishing},
  address = {Cham},
  doi = {10.1007/978-3-319-51829-9},
  copyright = {http://www.springer.com/tdm},
  isbn = {978-3-319-51829-9}
}

@misc{bravyi2026,
  author = {Bravyi, Sergey and Gosset, David and Liu, Yinchen and Wong, Benjamin},
  title = {Efficient quantum algorithm for {Heisenberg} spin systems},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.14401}{arXiv:2607.14401}}
}

@misc{cai2013,
  author = {Cai, Jin-Yi and Gorenstein, Aaron},
  title = {Matchgates revisited},
  year = {2013},
  howpublished = {\href{https://arxiv.org/abs/1303.6729}{arXiv:1303.6729}}
}

@article{chen2024,
  title = {Spectral {{Independence}} via {{Stability}} and {{Applications}} to {{Holant-Type Problems}}},
  author = {Chen, Zongchen and Liu, Kuikui and Vigoda, Eric},
  year = 2024,
  month = jul,
  journal = {TheoretiCS},
  volume = {3},
  eid = {16},
  eprint = {2106.03366},
  primaryclass = {cs.DS},
  issn = {2751-4838},
  doi = {10.46298/theoretics.24.16},
  archiveprefix = {arXiv}
}

@misc{chen2026,
  author = {Chen, Xiaoyu and Liu, Kuikui},
  title = {An {FPRAS} for counting common bases of two matroids},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2610.06724}{arXiv:2610.06724}}
}

@misc{hofgard2026,
  author = {Hofgard, Jake},
  title = {The geometry of {Lee--Yang} tensors},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2610.09485}{arXiv:2610.09485}}
}

@misc{wei2026,
  author = {Wei, Dongsheng},
  title = {Generators of stability-preserving semigroups, spectral gaps, and classical ground-state computation},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2609.26802}{arXiv:2609.26802}}
}

@misc{rayudu2026b,
  author = {Rayudu, Chaithanya and Misawa, Takahiro and Zhao, Andrew and Takahashi, Jun},
  title = {{Lee--Yang} theorem for fermions},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2609.23942v2}{arXiv:2609.23942v2}}
}

@misc{rayudu2026c,
  author = {Rayudu, Chaithanya and Takahashi, Jun and Parekh, Ojas and Zhao, Andrew},
  title = {Efficient classical simulation of {Fermi--Hubbard} models with {Kramers} symmetry},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2611.10039}{arXiv:2611.10039}}
}

@misc{rayudu2025,
  author = {Rayudu, Chaithanya and Takahashi, Jun},
  title = {Fast mixing of operator-loop path-integral quantum {Monte Carlo} for stoquastic {XY} {Hamiltonians}},
  year = {2025},
  howpublished = {\href{https://arxiv.org/abs/2509.21683}{arXiv:2509.21683}}
}

@misc{rayudu2026a,
  author = {Rayudu, Chaithanya and Takahashi, Jun},
  title = {Spectral gap of {Lee--Yang} {Hamiltonians}},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.10765}{arXiv:2607.10765}}
}

@misc{wong2026,
  author = {Wong, Benjamin and Bravyi, Sergey and Gosset, David and Liu, Yinchen},
  title = {{Lee--Yang} tensors and {Hamiltonian} complexity},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2602.03605}{arXiv:2602.03605}}
}

@misc{openai2026,
  author = {{OpenAI}},
  title = {Approximate counting of common bases of two matroids},
  year = {2026},
  howpublished = {\href{https://github.com/openai/math/tree/main/preprints/Approximate-counting-of-common-bases-of-two-matroids-September-23-2026}{Preprint, September 23}}
}

@misc{marwaha2026,
  author = {Marwaha, Kunal and Sud, James},
  title = {A complexity phase transition at the {EPR} {Hamiltonian}},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2604.13026}{arXiv:2604.13026}}
}

@article{lee1952,
  title = {Statistical {{Theory}} of {{Equations}} of {{State}} and {{Phase Transitions}}. {{II}}. {{Lattice Gas}} and {{Ising Model}}},
  author = {Lee, T. D. and Yang, C. N.},
  year = 1952,
  month = aug,
  journal = {Physical Review},
  volume = {87},
  number = {3},
  pages = {410--419},
  publisher = {American Physical Society},
  doi = {10.1103/PhysRev.87.410}
}

@article{patel2017,
   title={Deterministic Polynomial-Time Approximation Algorithms for Partition Functions and Graph Polynomials},
   volume={46},
   ISSN={1095-7111},
   url={http://dx.doi.org/10.1137/16M1101003},
   DOI={10.1137/16m1101003},
   number={6},
   journal={SIAM Journal on Computing},
   publisher={Society for Industrial \& Applied Mathematics (SIAM)},
   author={Patel, Viresh and Regts, Guus},
   year={2017},
   month=Jan, pages={1893--1919} 
}

@article{suzuki1971,
  title = {Zeros of the {{Partition Function}} for the {{Heisenberg}}, {{Ferroelectric}}, and {{General Ising Models}}},
  author = {Suzuki, Masuo and Fisher, Michael E.},
  year = 1971,
  month = feb,
  journal = {Journal of Mathematical Physics},
  volume = {12},
  pages = {235--246},
  publisher = {AIP},
  issn = {1527-2427},
  doi = {10.1063/1.1665583}
}

@misc{king2022,
  title = {An {{Improved Approximation Algorithm}} for {{Quantum Max-Cut}}},
  author = {King, Robbie},
  year = 2022,
  month = nov,
  howpublished = {\href{https://arxiv.org/abs/2209.02589}{arXiv:2209.02589}},
}

@inproceedings{harrow2020,
  address = {Chicago IL USA},
  title = {Classical algorithms, correlation decay, and complex zeros of partition functions of {Quantum} many-body systems},
  isbn = {978-1-4503-6979-4},
  url = {https://dl.acm.org/doi/10.1145/3357713.3384322},
  doi = {10.1145/3357713.3384322},
  language = {en},
  urldate = {2026-12-01},
  booktitle = {Proceedings of the 52nd {Annual} {ACM} {SIGACT} {Symposium} on {Theory} of {Computing}},
  publisher = {ACM},
  author = {Harrow, Aram W. and Mehraban, Saeed and Soleimanifar, Mehdi},
  month = jun,
  year = {2020},
  pages = {378--386},
}

@misc{yang2026,
  author = {Yang, Ziyi and Zhang, Yexin and Su, Yuexin and Wang, Xinzhao and Wang, Xiaoyang and Li, Tongyang},
  title = {Efficient classical algorithms for ground energy estimation of fermions with conjugate-pair orbital interactions},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2611.26382}{arXiv:2611.26382}}
}
\clearpage
\appendix
\crefalias{section}{appendix}
\normalsize
\Needspace{12\baselineskip}
\section{Precision in the contraction algorithm}\label{app:precision}

We give the bit bounds for \cref{thm:contract}. We first bound how
small a prefix can be, since we need relative error even in the
presence of cancellations. Normalize by $F(0)$ and restore this
scalar at the end. For fixed
$|z_i|\le1$, $P_j(s;z)/F(0)$ is a polynomial in $s$ of degree at most
$2M$, with constant one and no zeros in $\D$. Factoring it gives
\begin{align}
 \nu^{2M}\le |P_j(s;z)/F(0)|\le 2^{2M},\qquad
 \abs{\frac{\partial_s P_j}{P_j}}\le\frac{2M}{1-|s|}.
 \label{eq:magnitude}
\end{align}
The log derivative in one free coordinate is bounded by $1/\nu$. Thus $O(M\log(2/\nu)+\log(2/\tau))$ fractional bits
with a suitable constant suffice for absolute rounding of the
normalized values at relative precision $\tau$. The external
coordinates and $s$ can be rounded inside their disks. The logarithmic
derivative bounds show that an error $O(\nu\tau/M)$ per coordinate
costs $O(\tau)$ relative error.

\paragraph{Representing the queries.}
Use a dyadic $\eta$ within a factor of two below $c/\sqrt M$.
The bisection angles are dyadic multiples of $\pi$, so their unit
phases have short exact descriptions. For a recursive call at a point
$w$ in \cref{lem:predict}, approximate $w$ from inside its radial bound
by a complex dyadic within $c_2\nu\delta$ for a small constant $c_2$.
For instance, shrink the modulus by this tolerance when possible
and round both coordinate magnitudes toward zero. The derivative
bound for $H_\theta$ makes the resulting error $O(c_2\delta)$.
The branch calculation can use these approximations to the exact
points independently. In particular, rounding never increases the
recursive radius. At a dyadic $s$, comparing powers of $|s|^2$
to squared thresholds suffices to choose $k$ and the base case.
Square roots, the disk map and the roots of unity in \eqref{eq:dft}
only need polynomially many bits. In the nontrivial case
$r>\eta/100$ and $1-c_0 R^2\ge3/4$.
The principal logarithm at a numerical branch cut is used only
modulo $2\pi\ii$.

\paragraph{One run.}
By \eqref{eq:half}, $|\re H_\theta|\le2\log(2/\nu)$.
Each proposed probability is therefore at least a constant times
$\nu^2$. Round the smaller one to absolute error $O(\eta\nu^2)$
and obtain the larger by subtraction. Use the same dyadics for the
draw and its reciprocal. At a stopping test we include arithmetic
error in the prediction tolerance by reducing the interpolation
tolerances by a constant factor. The terminal weight has polynomial
bit length, since it is a product of $M$ reciprocals of short dyadics.
On accurate calls \eqref{eq:prod} gives $|X/P|\le e^{O(M\eta)}$ on
every path. It suffices to evaluate the terminal value to relative
error $c_3\tau e^{-C M\eta}$ for suitable absolute constants and to
sum rounded values to total error at most $\tau|P|/8$ in the mean.
This takes polynomially many bits by \eqref{eq:magnitude}. Range
reduction and power series suffice for the elementary functions.

\paragraph{Amplification.}
Take coordinatewise medians of independent complex estimates at
half the desired tolerance. If a strict majority lie within that
smaller disk then the median lies in the desired disk. We can
implement each amplified request by repeating a call at a fixed
internal tolerance $\delta/2$, since the predictions \emph{within}
those calls always need accuracy $\delta$, independent of the output
tolerance. This avoids any loss that compounds with depth. The number
of repetitions is $O(\log(2A))$ for $A$ direct requests. Impose the
proved caps on bisection, arithmetic precision, output size and all
loops, returning a fixed default on invalid input. Under the coupling
in \cref{thm:contract} no such fallback is required. The description
of an internal query consists of a prefix, a rounded radius and phase
data for at most $2M$ coordinates. It does not contain a copy of the
recursion tree. This proves the bit bound in \eqref{eq:time}.

\section{Extrapolating a trace}\label{app:rich}

\begin{proof}[Proof of \cref{lem:rich}]
Define $T(x)=x^{-1}\log A(x)$ with its removable value $\beta K$
at zero. In a unitary Schur basis $u_i$ of $T(x)$, its eigenvalues
are the diagonal entries. Thus, by \eqref{eq:rich} and scalar Jensen,
\begin{align*}
 |f(x)|=\abs{\tr e^{T(x)}}
 &\le \sum_i \exp(\re\ip{u_i}{T(x)u_i})\\
 &\le e^{1/2}\sum_i\exp(\ip{u_i}{\beta K u_i})
 \le e^{1/2}\tr e^{\beta K}<2Z .
\end{align*}
In particular the bound applies to complex $x$.

Choose $k$ so that $16k2^{-k}\le\eps/2$, and put
\begin{align}
 N_0=\lceil 100 S k^4\rceil,\qquad
 R_j=\lceil N_0/j^2\rceil,\qquad x_j=1/R_j,\qquad 1\le j\le k.
 \label{eq:nodes}
\end{align}
Use the linear combination with coefficients
$\lambda_j=\prod_{i\ne j}x_i/(x_i-x_j)$.
At the ideal points $y_j=j^2/N_0$ the absolute weights are
\begin{align*}
 \prod_{i\ne j}\frac{i^2}{|i^2-j^2|}
 =\frac{2(k!)^2}{(k-j)!(k+j)!}\le2.
\end{align*}
Rounding only decreases each numerator. Since
$0\le y_j-x_j\le j^4/N_0^2$, each difference changes by a relative
amount at most
\begin{align*}
 \frac{i^4+j^4}{N_0 |i^2-j^2|}\le \frac{2k^3}{N_0}\le\frac1{50k}.
\end{align*}
Thus the nodes are distinct and $|\lambda_j|\le4$.
At every $x_j\le1/(2S)$ the degree-$(k-1)$ Taylor polynomial of $f$
has error at most $4Z2^{-k}$ by Cauchy's bound. The linear combination
is exact on this polynomial at zero. Hence its error on $f$ is at
most $16kZ2^{-k}$. The estimates of $Q_{R_j}=f(x_j)$ contribute
at most $4k\cdot 2Z\eps/(32k)$ more. This leaves $\eps Z/4$ for
rounding. The weights are rational with polynomial bit length.
\end{proof}

\begin{proof}[Proof of the product bound in \cref{lem:spinprod}]
Introduce a separate formal variable for each term $K_j$, used in
both occurrences in \eqref{eq:palindrome}. The coefficient with
multiplicities $\alpha=(\alpha_1,\ldots,\alpha_m)$ in either
$A_*$ or the exact exponential has norm at most
\begin{align*}
 (\beta|x|)^{|\alpha|}\prod_j w_j^{\alpha_j}/\alpha_j! .
\end{align*}
This follows by expanding and replacing each operator by its norm
bound. Make a graph on the $|\alpha|$ occurrences, joining two when
their supports intersect. Set absent variables to zero. Operators in
different components commute, so each coefficient factors over the
components. On a component of size at most two the coefficients
agree. Indeed the linear coefficients agree, and reversing the
palindrome at $-x$ gives its inverse, forcing its quadratic term to
be half the square of its linear term.

For degree $p$, normalize the scalar coefficient bounds by their sum
$(B|x|)^p/p!$. This gives the multiplicity distribution of $p$
independent draws with probabilities $w_j/W$. A component of size
at least three contains an occurrence touching two others. Given
that occurrence, the chance that both specified others intersect
it is at most $(2d/W)^2$. Summing the two coefficient bounds gives
\begin{align*}
 \norm{A_*(x)-e^{\beta xK}}
 &\le 2\sum_{p\ge3}\frac{(B|x|)^p}{p!}
          p\binom{p-1}{2}(2d/W)^2
 =4W d^2(\beta|x|)^3e^{B|x|}.
\end{align*}
For the damped period there are at most $8m$ individual diagonal
insertions, each within $|x|^2/m$ of $I$. Expanding around the
identity bounds the extra error by
$e^{B|x|}(e^{8|x|^2}-1)$.

Choose, for example, $C=10^3$ in the definition of $S$. On the disk
$|x|\le 1/S$ the distances of $A,A_*,e^{\beta xK}$ from $I$ are all
at most $e^{B|x|+8|x|^2}-1<1/2$. On this ball the logarithm series
is $2$-Lipschitz in operator norm, by telescoping each power.
Since $\log e^{\beta xK}=\beta xK$, division by $|x|$ bounds the error
in \eqref{eq:rich} by
$2e^{B|x|}(4B(\beta d)^2|x|^2+16|x|)<1/2$.
All inequalities hold with slack on a neighborhood of the disk.
\end{proof}

\section{The Gaussian evaluation}\label{app:gauss}

We prove \cref{lem:gauss}. We recall the doubled matrices of
Rayudu et al.~\cite[Eqs.~(28)--(31) and (43)--(45)]{rayudu2026b}, since the
order of our factors and the absence of a number field in the
contracted answer are important.

\paragraph{The matrices.}
Let $\psi=(a_1,\ldots,a_n,a_1^\dagger,\ldots,a_n^\dagger)^\top$,
$\Gamma=\diag(I_n,-I_n)$, and write
\begin{align*}
 Q_0&=\begin{pmatrix} A&D\\ D^\dagger&-\bar A \end{pmatrix},&
 H_0&=\tfrac12\psi^\dagger Q_0\psi+\tfrac12\tr A.
\end{align*}
For $q=q^\sigma_{v,w}$, $\sigma=\pm1$, put
\begin{align*}
 U_q&=\begin{pmatrix}v&w\\ -\sigma\bar w&\sigma\bar v\end{pmatrix},&
 Q_q&=-\tfrac12\Gamma U_qU_q^\dagger .
\end{align*}
The canonical anticommutation relations give
$q=\tfrac12\psi^\dagger Q_q\psi$.
Since $U_q^\dagger\Gamma U_q=0$ we have $Q_q^2=0$ and
$\Gamma Q_q=Q_q^\dagger\Gamma\preceq0$.
Also $Q_0^\dagger\Gamma+\Gamma Q_0=2\diag(A,\bar A)\succeq0$.

Let $V$ be the ordered product over all $R$ periods, replacing
$e^{-x\beta H_0/2}$ by $e^{-x\beta Q_0/2}$ and each $L_q(y;g)$ by
$I+\zeta Q_q$ with $\zeta=g(1+y)/(1-y)$. Since $\re\zeta\ge0$,
\begin{align*}
 (I+\zeta Q_q)^\dagger\Gamma(I+\zeta Q_q)
 =\Gamma+2\re(\zeta)\Gamma Q_q\preceq\Gamma .
\end{align*}
The same inequality holds for $e^{-x\beta Q_0/2}$ by differentiating
$e^{-t Q_0^\dagger}\Gamma e^{-tQ_0}$ for $t\ge0$.
It is preserved under multiplication. The Gaussian trace formula gives
\begin{align}
 F(y)^2=e^{-\beta\tr A}
 \prod_{\ell=1}^{4mR}(1-y_\ell)^2\det(I_{2n}+V).\label{eq:det}
\end{align}

\paragraph{Why the trace is squared.}
For completeness, let $T$ be the product of the Fock-space exponentials
after removing the scalar factors. For a centered quadratic
$\widehat Q=\psi^\dagger Q\psi/2$ above, the anticommutation relations
give $[\widehat Q,\psi]=-Q\psi$. Thus $T^{-1}\psi T=V\psi$.
The trace of conjugation $B\mapsto T^{-1}BT$ on the operator space
is $\tr(T^{-1})\tr(T)$. It is also $\det(I+V)$, since the
antisymmetrized products of the $2n$ components of $\psi$ form a
basis and conjugation acts in degree $j$ by the $j$th exterior power.
To see the basis claim, change to Majorana generators. The ordered
products of distinct Majoranas are orthogonal for the trace inner
product and there are $4^n$ of them.

Reversing every Majorana word defines a linear anti-automorphism
preserving trace, since it fixes the identity and sends every other
basis word to itself up to sign. Each centered quadratic is a linear
combination of products of two distinct Majoranas, so reversal sends
it to its negative. Thus reversal sends $T$ to $T^{-1}$ and the two
traces agree. Restoring the scalars gives \eqref{eq:det}.

\paragraph{Nonvanishing without a field.}
For $0<u<1$ insert $u^{\sum_i n_i}$ once at the end of the Fock-space
trace, where $n_i=a_i^\dagger a_i$. In \eqref{eq:det} this multiplies
the scalar by $u^n$ and replaces $V$ by $V D_u$ with
$D_u=\diag(uI_n,u^{-1}I_n)$. Now
\begin{align*}
 (V D_u)^\dagger\Gamma(V D_u)\preceq D_u^\dagger\Gamma D_u
 \prec\Gamma.
\end{align*}
A $-1$ eigenvector would contradict the strict inequality. Thus the
modified polynomial is nonvanishing in the open polydisk.

At $y=0$ the original trace equals
$\tr[(P_0P_0^\dagger)^R]$, where $P_0$ replaces $T_k$ in $P$ by
$(I+g_kr_k)(I+g_ks_k)$. Every such factor is invertible since
$(I+gq)^{-1}=I-gq$. Thus $F(0)>0$. Letting $u\uparrow1$ gives
nonvanishing by Hurwitz's theorem, applied for instance on each line
$z\mapsto zy$ inside the polydisk.

\paragraph{Determining the sign and precision.}
At any query $|y_i|\le1-\nu$, radial factorization gives
\begin{align}
 |F(y)|\ge\nu^{4mR}F(0)
 \ge\nu^{4mR}2^n\exp\of{-R\of{xB+4\sum_k g_k}}.\label{eq:fbound}
\end{align}
The second inequality follows from
$\norm{P_0^{-1}}\le\exp(x B/2+2\sum_k g_k)$.
For $R\ge1+B$ the matrix exponentials have bounded arguments,
as $\norm{Q_0}\le 2W$, and $\norm{Q_q}\le1$.
All other doubled factors have norm at most $1+2/\nu$.
Consequently product norms and determinant expansion bounds are
at most $\exp(\poly(n,m,R,\log(2/\nu)))$. By multilinearity the
same bound, enlarged by a polynomial factor, controls the amplification
of errors in the entries. In view of \eqref{eq:fbound}, polynomially
many bits suffice to compute \eqref{eq:det} to relative error $2^{-b}$
in time polynomial in those parameters, $b$ and the input length.
One can truncate the matrix exponential series and compute determinants
of rounded dyadic matrices by rational elimination.

Finally follow $t\mapsto F(ty)$ from $t=0$ to $1$. The log derivative
of its square has modulus at most $8mR/(1-t(1-\nu))$.
With steps of length $(1-t(1-\nu))/(64mR)$, truncated at one,
the change of log is less than $1/2$ per step. There are
$O(mR\log(2/\nu))$ such steps. Start with the positive root at zero
and at each point choose the square root closest in argument to the
preceding one. A constant relative accuracy suffices to select the
sign, and the last evaluation supplies the requested accuracy.
This proves \cref{lem:gauss}. For $m=0$ the positive square root of
the free trace formula at real $\beta$ suffices directly.

\section{A signed flow for the return chain}\label{app:flow}

We prove \cref{lem:flow}. Order the $2M$ ports in consecutive wire
pairs. Write $u^i$ for $u$ with bit $i$ flipped, and $[x]$ for a
string $x$ with each bit repeated twice. Extend $\mu$ to all port
strings by the same product of gate entries for XYZ and by
\eqref{eq:paired} for real fermions.

\subsection{Amplitudes and a matrix decomposition}

\begin{lemma}\label{lem:mgi}
For XYZ there is an array $A$ with $|A(u)|^2=\mu(u)$ such that for all $u,v$,
\begin{align}
 \sum_{i:u_i\ne v_i}(-1)^{|\{j<i:u_j\ne v_j\}|}A(u^i)A(v^i)=0.
 \label{eq:mgi}
\end{align}
\end{lemma}
\begin{proof}
These are the matchgate identities~\cite{cai2013}. First order ports by
gate. Index the local amplitudes by the set of one bits and give each
the square root of the corresponding gate entry as its modulus.
For four ports, with inputs followed by outputs, choose phases so that
\begin{align}
 a_\varnothing a_{1234}-a_{12}a_{34}+a_{13}a_{24}-a_{14}a_{23}=0 .
 \label{eq:four}
\end{align}
The four products have moduli $a_+,b_+,a_-,b_-$ from \eqref{eq:gate}.
Each has an independent phase. Four segments can close if the largest
length is at most the sum of the others, as proved after \eqref{eq:gate}.

Take the product of the local amplitudes. A nonzero summand in
\eqref{eq:mgi} requires both strings to be odd on the gate containing
$i$ and even on all other gates. On that gate two differences cancel
in pairs. Four differences give \eqref{eq:four} up to sign, since
the odd patterns must be a singleton and its complement.

To reach wire order, swap adjacent ports, multiplying an amplitude by
$-1$ if both swapped bits are one. If the two strings have bits
$(p,q)$ and $(r,t)$ there, terms outside the pair acquire the common
factor $(-1)^{pq+rt}$. For a toggle of the old first bit the extra
factor $(-1)^{q+t}$ cancels the change of prefix sign. The old second
bit gives $(-1)^{p+r}$ twice. This proves the identity in wire order.
\end{proof}

\begin{lemma}\label{lem:pfmgi}
For any complex skew-symmetric matrix $\mathcal B$ on the ports,
$A(u)=a\operatorname{Pf}\mathcal B[\supp u]$ satisfies \eqref{eq:mgi}.
\end{lemma}
\begin{proof}
With creation operators in port order, Pfaffian expansion gives
\begin{align*}
 \ket A &= a\exp\left(\sum_{i<j}\mathcal B_{ij}a_i^\dagger a_j^\dagger\right)\ket 0,&
 a_i\ket A &=\sum_j \mathcal B_{ij} a_j^\dagger\ket A .
\end{align*}
Skew symmetry gives
$\sum_i(a_i\otimes a_i^\dagger+a_i^\dagger\otimes a_i)\ket A\ket A=0$.
The $(u,v)$ coordinate is \eqref{eq:mgi}.
\end{proof}

For bit strings $r,s$, the sum $r+s$ below is over the integers. An
entry depending only on $r+s$ is unchanged if we exchange $r_i$ and
$s_i$ at a single coordinate. This symmetry will cancel every term
at a two-defect configuration.

\begin{lemma}\label{lem:balance}
Let $p,q$ be nonzero complex arrays on $d$ bits with $a=\norm p^2$ and
$b=\norm q^2$. There exists a matrix $G$ whose entries $G_{rs}$ depend
only on $r+s$ such that
\begin{align}
 Gq=\bar p/a,\qquad Gp=\bar q/b,\qquad \norm G\le1/\sqrt{ab}.
 \label{eq:balance}
\end{align}
\end{lemma}
\begin{proof}
Start with $u=p/\sqrt a$ and $v=q/\sqrt b$. Split the arrays into
$u_0,u_1$ and $v_0,v_1$ at the first bit. The real symmetric matrix
with entries $\re(u_i^*u_j-v_i^*v_j)$ is traceless. The normalized sum
and difference of two real orthonormal eigenvectors give a basis in
which both diagonal entries vanish. In this basis corresponding child
arrays have equal norm.

Repeat separately in each child. The resulting real orthogonal matrix
$U$ has product rows, orthogonal at the first bit where two branches
differ. The entries of $P=Up/\sqrt a$ and $Q=Uq/\sqrt b$ now have
$|P_i|=|Q_i|$. Set $c_i=\bar P_i/Q_i=\bar Q_i/P_i$ when nonzero and
zero otherwise. Then $G=U^\top\diag(c_i)U/\sqrt{ab}$ satisfies
\eqref{eq:balance}. Each product $U_{ir}U_{is}$ depends only on $r+s$.
\end{proof}

\begin{lemma}\label{lem:split}
Let $p,q$ be complex arrays on $M$ bits with $p^*q=0$ and
$\norm q\le\norm p$. There are matrices $T^k$ on the bits other than
$k$, of norm at most one and with entries depending only on the sum
of their indices, such that
\begin{align}
 H^k_{xy}=(y_k-x_k)T^k_{x_{-k},y_{-k}},
 \qquad \sum_{k=1}^M H^k p=\bar q .
 \label{eq:split}
\end{align}
\end{lemma}
\begin{proof}
Induct on $M$. The zero-dimensional case and $q=0$ are immediate.
By rescaling $q$ we can assume equal norms. Use the first real basis
change in \cref{lem:balance} so the two pairs of children $p_j,q_j$
have equal norms. Put
\begin{align*}
 \alpha_j=p_j^*q_j/\norm{p_j}^2,\qquad w_j=q_j-\alpha_j p_j ,
\end{align*}
using zero at a null child. Then $p_j^*w_j=0$ and
$\norm{w_j}\le\norm{p_j}$. Apply induction to the two pairs $p_j,w_j$
and combine the two matrices at each later bit by direct sum on the
first bit. This supplies $(\bar w_0,\bar w_1)$.

It remains to produce the conjugate of $(\alpha_0 p_0,\alpha_1 p_1)$.
Let $a=\norm{p_0}^2$, $b=\norm{p_1}^2$. Orthogonality gives
$a\alpha_0+b\alpha_1=0$, so if $ab=0$ the desired correction vanishes.
Otherwise take $G$ from \cref{lem:balance} for $p_0,p_1$. Then
\begin{align*}
 T^1=a\bar\alpha_0 G=-b\bar\alpha_1 G,\qquad
 \begin{pmatrix}0&T^1\\-T^1&0\end{pmatrix}
 \binom{p_0}{p_1}=\binom{\overline{\alpha_0 p_0}}{\overline{\alpha_1 p_1}} .
\end{align*}
The norm is at most $\min(a,b)/\sqrt{ab}\le1$ since
$|\alpha_j|\le1$. Undo the real basis change. For the first bit this
multiplies the skew matrix by a determinant sign. For a later bit it
replaces a direct sum by $\sum_{j=0,1}e_j e_j^\top\otimes T_j^k$
for real orthonormal $e_j$. Both the norm bound and the dependence
on coordinate sums are preserved.
\end{proof}

\subsection{From the identities to the variance bound}

\begin{proof}[Proof of \cref{lem:flow}]
Take amplitudes $A$ satisfying \eqref{eq:mgi} with $|A(u)|^2=\mu(u)$,
using \cref{lem:mgi} for XYZ and \cref{lem:pfmgi} for real fermions.
Extend $f$ by zero off $\Om$. Let
$S_0=\sum_{\Om_0}\mu(x)f(x)^2$ and $\sigma=\sqrt{S_0/Z_0}$.
If $\sigma=0$ we are done. Set
\begin{align*}
 p_x=A([x]),\qquad q_x=p_x f([x])/\sigma .
\end{align*}
These vectors are orthogonal and have norm $\sqrt{Z_0}$. Take
$T^k$ from \cref{lem:split}.

\paragraph{Balance.}
For each $k$, put $10$ at wire $k$ in $U_r$ and $01$ there in $V_s$,
and place $[r]$ and $[s]$ on the other wires, respectively.
The centers $U_r$ are distinct as $k,r$ vary. At each differing
port $i$ the sign $\epsilon_i$ in \eqref{eq:mgi} is $+$ for the first
port of a wire and $-$ for the second, since previous wires contribute
an even number of differences. Put
\begin{align}
 d_{kri}=\re\ofb{\epsilon_i A(U_r^i)
       \sum_{s:(U_r)_i\ne(V_s)_i} T^k_{rs} A(V_s^i)} .
 \label{eq:demand}
\end{align}
Here the dependence of $U,V$ on $k$ is implicit.
By \eqref{eq:mgi}, $\sum_i d_{kri}=0$ for every center.
A nonzero amount is always on a supported neighbor with zero or
two defects.

\paragraph{Cancellation.}
For $i$ on a wire $h\ne k$, each term has $r_h\ne s_h$.
Exchange these two bits and use the other port of $h$. This gives
the same two toggled strings and the same entry of $T^k$, with the
opposite sign. Thus these terms cancel in
$\sum_{k,r,i}d_{kri}f(U_r^i)$. On wire $k$, flipping the first port
changes $10$ to $00$ and $01$ to $11$. Flipping the second reverses
these roles and changes the sign. The total at $[x]$ is precisely
$\re[p_x\sum_k(H^k p)_x]=\mu([x])f([x])/\sigma$ by \eqref{eq:split}.
It follows that
\begin{align}
 \sum_{k,r,i}d_{kri}f(U_r^i)=S_0/\sigma .\label{eq:current}
\end{align}

\paragraph{Cost.}
For fixed $k,i$, omitting zero denominators,
\begin{align*}
 \sum_r\frac{d_{kri}^2}{\mu(U_r^i)}\le\sum_s\mu(V_s^i).
\end{align*}
Indeed, divide out $|A(U_r^i)|^2$ in \eqref{eq:demand} and use
$\norm{T^k}\le1$. For $i$ on $h\ne k$, only the two off-diagonal
blocks $r_h\ne s_h$ remain. They have orthogonal domains and ranges,
so the same norm bound holds. On wire $k$ the two ports together
cost at most $Z_0$. Each two-defect state is counted at most four
times, twice for the choice of $k$ and twice for the port on the
other wire. The total cost is at most $MZ_0+4Z_2$.

For each center with supported neighbors, choose one of maximum weight,
say $y_{kr}$. Subtract $f(y_{kr})$ at that center in \eqref{eq:current}.
Balance leaves the sum unchanged. Cauchy--Schwarz gives
\begin{align*}
 Z_0 S_0
 &\le (MZ_0+4Z_2)
 \sum_{k,r,i}\mu(U_r^i)\of{f(U_r^i)-f(y_{kr})}^2
 \le 2(MZ_0+4Z_2)\DD(f).
\end{align*}
Here we omit centers without supported neighbors. Two distinct
supported neighbors differ on exactly two ports. For XYZ the two
ports must belong to one gate by even parity.
The weight in the sum is the smaller endpoint weight, and a pair at
distance two has only two common neighbors in the cube.
Dividing by $Z_0$ proves the lemma.
\end{proof}

\section{Analysis of the temperature schedule}\label{app:anneal}

\begin{proof}[Proof of \cref{lem:count}]
We use $\pi_i$ for $\pi_{\gamma_i}$ in this proof. It is the law on
perfect configurations at temperature parameter $\gamma_i$.
The supports are the same at all positive $\gamma_i$ and contain the
support at zero. Define
\begin{align*}
 r_i(x)=\frac{\pi_{i-1}(x)}{\pi_i(x)}
 =\frac{w_{\gamma_{i-1}}(x)}{w_{\gamma_i}(x)}
       \frac{Z^+_{\gamma_i}}{Z^+_{\gamma_{i-1}}},\qquad
 Y=\prod_{i=1}^l r_i(X_i).
\end{align*}
The algorithm need not know the normalizations. We have
$\widehat Q=Q(\beta)/Y$ whenever $Y>0$. We show that $Y$ is close to one.

\paragraph{Independent second moments.}
Put $F(t)=\log Z^+_{e^t}$. The nonnegative series for the shifted
weights imply that $F$ is convex and increasing. At every $\gamma>0$,
the largest singular value of the half product is at most
$e^{\gamma W/(2R)}$ and the smallest is at least $e^{-\gamma W/(2R)}$.
Taking the trace of the powered palindrome gives
\begin{align*}
 n'\log 2\le F(t)\le n'\log 2+2 e^t W,\qquad
 0\le F'(t)\le F(t+1)-F(t)\le 2e^{t+1}W .
\end{align*}
In particular $F'\le2eB$ for $t\le\log\beta$. Because each shifted
weight is nondecreasing,
\begin{align*}
 r_1\le e^{2\gamma_1 W},\qquad
 r_i\le e^{2eBh}\quad(i\ge2).
\end{align*}
Both bounds are at most two. All $r_i$ have mean one under $\pi_i$.

For $i\ge1$ write $t_i=\log\gamma_i$ and introduce the extra point
$t_* = t_1-h$ just for this estimate. For $i\ge2$, convexity of the
log of each shifted path weight gives
\begin{align*}
 \E_{\pi_i} r_i^2
 &=\frac{Z^+_{\gamma_i}}{(Z^+_{\gamma_{i-1}})^2}
     \sum_x\frac{w_{\gamma_{i-1}}(x)^2}{w_{\gamma_i}(x)}
 \le \exp\of{F(t_i)-2F(t_{i-1})+F(t_{i-1}-h)} .
\end{align*}
The sum is over positive support and the last argument is $t_*$
when $i=2$. Summing the second differences leaves just the last
first difference minus the first one. Using
$\E_{\pi_1}r_1^2\le e^{2\gamma_1 W}$ gives
\begin{align}
 \prod_{i=1}^l\E_{\pi_i}r_i^2\le
 \exp(2c\tau^2+2eBh).\label{eq:indep}
\end{align}
The same bound holds for $l=1$.

\paragraph{One dependent trajectory.}
Take $b=O(M^4\log(2l/\tau))$ return steps per temperature so that,
by \cref{lem:trace}, the transition at each stage contracts mean-zero
$L^2(\pi_i)$ functions by a factor at most
$\alpha=c\tau^2/l$. For $a=0,1,2$ consider the law of the current
state weighted by the product of the $r_j(X_j)^a$ so far and normalized
to have mass one. When $a=0$ use weight one everywhere. We claim
that the density of this law after stage $i$ has $L^2(\pi_i)$ norm
at most eight.

Initially the density is one. Moving a density $g$ from $\pi_{i-1}$
to $\pi_i$ gives $g r_i$, with squared norm
$\E_{\pi_{i-1}}g^2 r_i\le2\E_{\pi_{i-1}}g^2$.
After the $b$ return steps, reversibility gives a density $v$ with
$\norm{v-1}_{2,\pi_i}\le8\sqrt2\alpha$. Therefore the multiplier for
the unnormalized moment satisfies
\begin{align}
 \abs{\E_{\pi_i} v r_i^a-\E_{\pi_i}r_i^a}
 \le 32\sqrt2\alpha.\label{eq:moment}
\end{align}
Since $0\le r_i^a\le4$ and $\E_{\pi_i}r_i^a\ge1$, the updated density
$v r_i^a/\E_{\pi_i}v r_i^a$ has norm less than eight for small $c$.
This proves the claim.

Multiplying \eqref{eq:moment} over $i$ gives
$\E Y\ge e^{-O(l\alpha)}$ and, by \eqref{eq:indep},
$\E Y^2\le e^{O(c\tau^2+l\alpha)}$.
It follows that $\E(Y-1)^2=O(c\tau^2)$. Choose $c$ small enough
that $|Y-1|\le\tau/4$ except with probability $1/16$.
On this event the denominator in \eqref{eq:anneal} is positive
and the relative error after inversion is at most $\tau/2$.

\paragraph{Time spent on excursions.}
The case $a=0$ shows that the law at the end of stage $i-1$ has
total variation distance at most $6\alpha$ from $\pi_{i-1}$.
From $\pi_{i-1}\le2\pi_i$ the expected number of elementary steps
for $b$ returns is at most $4b$, by stationarity at returns and
\cref{lem:trace}. We need no uniform bound from a single starting
configuration. Let $C_i$ be the elementary step count in stage $i$
of the uncapped algorithm and $T=256bl$. Comparing the bounded
observable $\min(C_i,T)$ at the two initial laws gives
\begin{align*}
 \Pr\of{\sum_i C_i\ge T}
 \le\frac{\sum_i\E\min(C_i,T)}{T}
 \le\frac{4bl}{T}+6l\alpha\le 1/16
\end{align*}
for sufficiently small $c$. Thus we may stop after $T$ elementary
steps in total. Evaluating a weight ratio from scratch costs $O(M)$
per temperature. Since $l=O(h^{-1}\log(2+(1+B)/\tau^2))$, this proves
the operation count.

\paragraph{Finite precision.}
Take the ladder length by an upper bound if necessary, for example
$1+\lceil h^{-1}\rceil\lceil\log_2(2+B/(c\tau^2))\rceil$.
All gate exponent arguments are bounded. The support can be tested
exactly from $\gamma=0$ and the rational coefficients. For a small
positive argument $z$, evaluate $\sinh z$ as $z$ times its regular
power series factor. Positive entries and ratios can be stored with a
binary exponent. Their logarithms have polynomial bit length by the
input bounds and the ladder length. Round each transition law within
$1/(32T)$ in total variation, placing residual probability on holding.
By coupling this costs at most $1/32$ in failure probability. Uniform
choices from a finite list can likewise be rounded on a dyadic grid.
Compute each positive local factor of the output to relative error
at most $\tau/(100lM)$, with comparable precision for the scalar
and product arithmetic. This costs less than the remaining error
budget. All these operations take polynomial bit time, completing
the proof.
\end{proof}

\Needspace{11\baselineskip}
\section{A shorter product for the XYZ ground energy}\label{app:direct}

For normalized additive error we can avoid the factor $m$ in the
size of the network. The following argument uses the same sampler and
only one randomly chosen product.

\begin{proposition}\label{prop:direct}
For the model in \eqref{eq:xyz}, there is a randomized classical
algorithm estimating $E_0$ within $\eps W$ with probability at least
$3/4$ in $\tO(m+n^5\eps^{-13})$ arithmetic and random access operations.
\end{proposition}
\begin{proof}
Work in the basis of \eqref{eq:rotate} before lifting the fields.
Write $V=K/W=\sum_j p_j G_j$, with $p_j=w_j/W$ and $G_j=K_j/w_j$
for nonzero terms. The $G_j$ are real symmetric contractions with
nonnegative off-diagonal entries. Let $\lambda=\lmax(V)$,
$t=\eps/512$, $T=\lceil n/t^2\rceil$ and $b=\lfloor 1/(32t)\rfloor$.
We may assume $W>0$ and $n\ge1$.

Draw $T$ independent indices from $p$. In order of application,
use the filters $I+tG_j$. After every $b$ filters touching a site $i$,
insert $I+t X_i$ on that site, counting separately at each site.
There are at most $2T/b\le128tT$ extra factors.
Let $A$ be this product and set $u=\ket{+}^{\otimes n}$,
$Z_A=\bra u A\ket u$. We estimate $-W\log Z_A/(tT)$.

\paragraph{The lower bound.}
For $G=G_j$, $y>0$ entrywise and $v=(I+tG)y$, set
$C=G(I+tG)^{-1}$. The matrix $C$ has nonnegative off-diagonal
entries. Indeed $G$ is a direct sum of blocks of size at most two,
and on a two-dimensional block the off-diagonal entry is divided by
$\det(I+tG)>0$. Also $C\succeq G-2tI$ by the scalar inequality on
$[-1,1]$. Since $\log z\ge1-1/z$,
\begin{align}
 \diag(\log v-\log y)\succeq
 t\diag\of{\frac{(Cv)_i}{v_i}}\succeq t C\succeq tG-2t^2I .
 \label{eq:filter}
\end{align}
The middle inequality follows by writing the quadratic form of the
difference divided by $t$ as
$\sum_{i<j} C_{ij}v_iv_j|z_i/v_i-z_j/v_j|^2$ on a vector $z$.
The extra factors only increase the entries. Telescope
\eqref{eq:filter} and test on a fixed top eigenvector $\psi$ of $V$.
Since $Z_A$ is the uniform average of $(Au)_i/u_i$, it is at least
$2^{-n}$ times their maximum. Thus
\begin{align*}
 \log Z_A\ge t\sum_{\ell=1}^T
 \bra\psi G_{j_\ell}\ket\psi-2t^2T-n\log2 .
\end{align*}

\paragraph{The upper bound.}
Let $y_\ell$ be the normalized vector before filter $\ell$ and put
$a_\ell=\bra{y_\ell}G_{j_\ell}\ket{y_\ell}$. The growth of the log
norm is at most $t a_\ell+t^2/2$, by squaring the norm and using
$\log(1+x)\le x$. The extra factors cost at most $128t^2T$. Hence
\begin{align*}
 \log Z_A\le\log\norm{Au}\le t\sum_{\ell=1}^T a_\ell+129t^2T .
\end{align*}
The lower sum has mean $T\lambda$. Each upper summand has conditional
mean at most $\lambda$ given the past. In both cases the sum of
the centered differences has variance at most $T$, by orthogonality
of martingale differences. Except with probability $1/32$ both
deviations are at most $8\sqrt T$. Consequently
$|\log Z_A/(tT)-\lambda|\le137t$. A constant relative estimate of
$Z_A$ with log error at most one suffices, since $1/(tT)\le t$.

\paragraph{Counting this product.}
Close the product with $uu^\dagger=\prod_i(I+X_i)/2$.
Lift every one-site $X_i$ to $X_i X_a$ on one common extra spin,
including the boundary factors. As before this doubles the trace.
Keep the extra factors and the boundary fixed. For $0\le\theta\le1$
replace each random filter by
\begin{align*}
 (I+\theta tG_j)/(1-\theta t).
\end{align*}
Restore the known factor $(1-t)^T/2$ at the end.
There are $M=O(n+T)$ wires. The local amplitudes of
\cref{lem:mgi} exist throughout. For the two-site filters the four
lengths, before the common scalar, are
$1\pm\theta t V_e/w_e$ and $\theta t(J_e\pm U_e)/w_e$.
The lifted factors have lengths proportional to $1,1,r,r$ with
$0\le r\le1$. These lists satisfy the polygon inequalities.
The other gates are diagonal.

At $\theta=0$ the lifted trace is $2(1+t)^P$, where $P$ counts the
extra factors. To sample a perfect state choose independent uniform
initial site bits and independently flip at each extra factor with
probability $t/(1+t)$. Each boundary factor closes its site by the
unique required flip. Choose the initial auxiliary bit uniformly
and toggle it with each physical flip on a lifted gate. It closes
automatically. This gives precisely the perfect law at zero.

\paragraph{Bounding two insertions.}
For a specified pair of defects, insert two $X$'s in the trace.
Conjugation by $\prod_i Z_i$ on the physical sites identifies
the two auxiliary sectors. An auxiliary insertion contributes its
sector sign and each physical insertion changes sign under conjugation,
so the two contributions agree. We work in the plus sector.

Move the earlier physical insertion backward in the order of
application toward the initial boundary. At a two-site filter
$F=I+\theta tG_j$ on sites $i,j'$ the following inequality holds
entrywise, also after multiplication by a common positive scalar,
\begin{align}
 X_i F\le (1+3t)F X_i+2t F X_{j'} .\label{eq:move}
\end{align}
Indeed the single-flip entries on the left are bounded respectively
by $1+t$ and $t$, and the diagonal entries of $F$ are at least $1-t$.
At a one-site filter the first term suffices. Gates on other sites
commute with the insertion. At a factor $I+tX_i$ absorb it using
$X_i(I+tX_i)\le t^{-1}(I+tX_i)$ entrywise. The boundary absorbs an
insertion at no cost.

Before absorption or a switch of sites, at most $b$ incident filters
are crossed. The coefficient of a path staying on that site is at
most $e^{3tb}$ and the sum of the coefficients of all first switches
is at most $2tb e^{3tb}<1/2$. After a switch the same bound applies
on the new site. Summing the geometric series costs at most $3/t$
per insertion. Absorbing the first insertion leaves every extra factor in place. We can therefore repeat the bound for the second insertion even if it reaches the same factor.
Thus $\rho\le 9\binom M2/t^2$. With $D=10M^2/t^2$ in
\cref{alg:return}, the proof of \cref{lem:trace} gives relaxation
time $O(M^4/t^4)$ and expected return time at most two.

\paragraph{Number of temperatures.}
All variable entries have nonnegative power series in $\theta$
up to $\theta=2$. For example,
$(1+\theta t a)/(1-\theta t)$ has this property for $a\ge-1$.
If $Q(\theta)$ is the lifted trace, then for $0\le\theta\le2$,
\begin{align*}
 1\le Q(\theta)/Q(0)\le
 \of{\frac{1+\theta t}{1-\theta t}}^T\le \exp(3\theta tT).
\end{align*}
The lower bound follows by monotonicity. For the upper bound take
operator norms in the plus sector, using that $u$ attains the norm
of every extra factor. Convexity therefore bounds the derivative
of $\log Q(e^s)$ for $s\le0$ by $6tT/\log2$, using the secant to
$s+\log2$. These are exactly the two bounds used in
\cref{app:anneal} for the initial jump and the final first difference.
With a constant tolerance, take the first positive $\theta$ of order
$1/(1+tT)$ and log spacing of the same order, with sufficiently
small constants. The same proof uses $\tO(1+tT)$ stages and
$\tO(M^4/t^4)$ elementary steps per stage on average with the total
cap. Amplify to failure probability at most $1/8$.
Form the cumulative weights of $p$ in $O(m)$ operations and sample
by binary search. A uniform dyadic grid of size at least $32mT$
makes the probability of a mismatch in any of the $T$ draws at
most $1/32$, by a union bound over the breakpoints.
Substitution of $T$ and $t$ gives
$\tO(m+(1+tT)M^4/t^4)=\tO(m+n^5\eps^{-13})$, as claimed.
\end{proof}

\section{Finding a real orbital basis}\label{app:basis}

The real condition can hold even when every orbital in the input
is complex. We give a randomized test that produces a suitable
basis when one exists. We first test the supplied list of factors.
\Cref{sec:symplectic} shows how to test a larger class by
changing the factors of some interactions.

\subsection{A common basis for the supplied factors}

For each $q=q^\sigma_{v,w}$ in \eqref{eq:q} form its skew matrix
$B_q=\sigma(vw^\top-wv^\top)$. It determines $q$, since
$B_q B_q^\dagger=vv^\dagger+ww^\dagger$. Under a unitary basis
change with columns $V$ the hopping matrix becomes $V^\dagger A V$
and each skew matrix $B$ in $\{D\}\cup\{B_q\}$ becomes
$V^\dagger B\bar V$.

\begin{proposition}\label{prop:realbasis}
For rational complex data a common real basis for these matrices
exists if and only if there is a nonsingular solution of the real
linear system
\begin{align}
 S^\top=S,\qquad S\bar A=A S,\qquad S\bar B=B\bar S
 \quad\text{for every listed skew matrix }B. \label{eq:realspace}
\end{align}
On this class the partition and energy estimates of
\cref{thm:realferm} take randomized polynomial time without a
supplied change of basis, using the original scale $W$ of \cref{sec:models}.
\end{proposition}

\begin{proof}
A real basis gives $S=VV^\top$. Conversely let $S$ be a nonsingular
solution and $P=(S^\dagger S)^{1/2}$. Since $S^\dagger=\bar S$,
the relations and their conjugates give
$P^2\bar A=\bar A P^2$ and $P^2\bar B=\bar B\bar P^2$.
The same identities hold for $P^{-1}$ by interpolation on its
positive spectrum. Thus the unitary polar factor $U=SP^{-1}$
satisfies the same intertwining equations. It is symmetric since
$P^\top=(SS^\dagger)^{1/2}$ and
$(SS^\dagger)^{-1/2}S=SP^{-1}$.
The antiunitary map $x\mapsto U\bar x$ squares to the identity.
Its fixed vectors form a real space of dimension $n$ with real
inner products. Indeed every vector is the sum of a fixed vector
and $\ii$ times a fixed vector. Take an orthonormal basis of this
space for the columns of $V$. Then $U=VV^\top$, which gives the
desired reality. A real transformed $B_q$ is the oriented area form
of a real two-plane, since its two nonzero singular values are one.
Choose real orthonormal vectors spanning that plane with the indicated
orientation.

Solve \eqref{eq:realspace} by rational elimination. For a rational
basis of this solution space take a linear combination with independent
uniform coefficients in $\{1,\ldots,64n\}$. If the determinant is not
identically zero, it vanishes with probability at most $1/64$ by the
polynomial root bound in several variables. An invertible witness
has polynomial bit length. A failed trial can be reported as
inconclusive and repeated.

\paragraph{Precision.}
The following details let us use a possibly irrational basis.
For the sampled rational $S$, its norm and inverse norm are at most
$2^{\poly(L)}$ by the minor formulas, with $L$ the input length.
The polar factor can be found to $p$ bits with polynomial work.
For example, after a positive power-of-two rescaling, iterate
$X\mapsto(X+(X^\dagger)^{-1})/2$. Singular vectors stay fixed and
each singular value follows $x\mapsto(x+1/x)/2$. After one step the
values are at least one, and $x_{\rm new}-1\le(x-1)/2$ thereafter.
Thus polynomially many iterations suffice. Round after each step
using polynomially many guard bits, since the derivative norm on
matrices of least singular value at least $\delta$ is at most
$(1+\delta^{-2})/2$ and the starting lower bound is inverse exponential.
For the real fixed space use the real projector
$x\mapsto(x+U\bar x)/2$ in dimension $2n$. At each orthogonalization
step some projected coordinate has residual norm at least $1/\sqrt{2n}$
by the residual trace. Choosing a column within a factor two of the
maximum therefore needs only polynomial precision. The same procedure
on $B_q B_q^\dagger$ gives the first vector of each real plane, and
the second follows by applying $-B_q$ to the first, in the new basis.

We now bound the effect of rounding the data. Symmetrize the
real hopping approximation and add its certified norm error times
the identity to keep it positive semidefinite. Antisymmetrize the
pairing matrix. For the interaction factors use
$\ii c(u)d(\bar u)$ with $u=(v+\ii\sigma w)/\sqrt2$ and round $u$
inward to norm at most one. The proof in \cref{sec:realferm}
allows any such $u$. Its adjoint factor uses $\bar u$ in place
of $u$, and \eqref{eq:realpf} holds with $h_l=1$ for these ports.
In particular, the two families are still conjugate and
$\|c(u)\|,\|d(\bar u)\|\le\|u\|$ by the anticommutator identity.
An orbital error $\eta$ therefore changes one such factor by at most
$2\eta$ and one interaction by at most $8U_k\eta$.
A quadratic coefficient error $\eta$ per entry costs $O(n^2\eta)$
in operator norm by the triangle inequality. When $B>0$ take enough bits to make the total Hamiltonian
error at most $\min\{W,\eps/(20\beta)\}$. By eigenvalue comparison
this changes the log partition function by at most $\eps/20$.
The entrywise sum of transformed pairing magnitudes grows by at most
a polynomial factor by Frobenius norm invariance. We can keep the
increase from rounding in the sum of term bounds below $W$ as well.
Thus the new $B$ is at most a polynomial in $n$ times the original one.

Use relative error $\eps/2$ for the rounded instance and amplify
its success probability to at least $7/8$. Including the probability
of missing a nonsingular witness gives success probability at least
$3/4$. For ground energy use \cref{sec:energy} with the original $W$.
This proves the change of basis claim in \cref{thm:realferm}.
\end{proof}

\subsection{Changing the two factors of an interaction}\label{sec:symplectic}

We can sometimes make a product $r_k s_k$ real even when the
individual factors admit no common real basis. The replacement applies
to all interactions on two mutually orthogonal orbital pairs and
to some overlapping pairs. The resulting list still has to pass
a simultaneous reality test.

Absorb the sign of each $q^\sigma_{v,w}$ into $w$. For a single
interaction $r s$ let $Y$ be the matrix of its four orbital columns
in order, and set
\begin{align*}
 J_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 J=\diag(J_2,J_2),\qquad G=Y^\dagger Y.
\end{align*}
Call an interaction eligible for the replacement below if
\begin{align}
 GJ=J\bar G . \label{eq:symp-gram}
\end{align}
For example, $G=I$ suffices. More generally the off-diagonal
two-by-two block $R$ of $G$ must have the form
$\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)$.
Put $c^2=|a|^2+|b|^2$. The diagonal blocks are identity matrices
and $R^\dagger R=c^2 I$, so $0\le c\le1$.

\begin{proposition}\label{prop:symp}
In \cref{prop:realbasis} keep the original test for ineligible
interactions. For each eligible interaction with $c=1$ omit the
interaction entirely. For the remaining eligible interactions
replace the two skew matrices $B_r,B_s$ in \eqref{eq:realspace}
by the single rational skew matrix
\begin{align}
 C=Y G^{-1}JY^\top .\label{eq:symp-C}
\end{align}
A nonsingular solution to the resulting system still suffices for
both randomized polynomial-time estimates.
\end{proposition}

\begin{proof}
For a four-column matrix $Y$ define the row of linear forms
\begin{align*}
 L(Y)_j=a(Y_j)+\sum_{k=1}^4 J_{kj}a(Y_k)^\dagger .
\end{align*}
The first two entries are
$a(Y_1)-a(Y_2)^\dagger$ and $a(Y_2)+a(Y_1)^\dagger$.
Multiplying gives $2r$, and the next two give $2s$. Moreover
\begin{align*}
 \left[\{L(Y)_i,L(Y)_j\}\right]_{ij}
 =GJ+(GJ)^\top=GJ-J\bar G=0 .
\end{align*}
Thus the fourfold product is alternating in the four linear forms.
If $M J=J\bar M$ then $L(YM)=L(Y)\bar M$, and multiplying all
four entries in order multiplies the product by $\det\bar M$.
For $c=1$ the Gram matrix has rank two. Its nullspace is invariant
under $x\mapsto J\bar x$. For any nonzero $x$ in that nullspace,
$L(Y)\bar x=a(Yx)+a(YJ\bar x)^\dagger=0$. Hence $rs=0$.

For $c<1$ put $X=YG^{-1/2}$. The positive inverse square root
obeys the same intertwining relation as $G$, by polynomial
interpolation with real coefficients. Thus $X^\dagger X=I$,
$XJX^\top=C$, and
\begin{align*}
 r s=\tfrac14\sqrt{\det G}\,\prod_{j=1}^4 L(X)_j
 =\tfrac14(1-c^2)\prod_{j=1}^4 L(X)_j .
\end{align*}
Any other orthonormal frame $X'$ with $X'JX'^\top=C$ has the
same column space since $CC^\dagger=XX^\dagger$. Write $X'=XM$
for a unitary matrix $M$. Then $MJM^\top=J$, giving
$MJ=J\bar M$ and $\det M=1$ by taking Pfaffians. The product
therefore has exactly the same value for $X'$.

In the basis supplied by \cref{prop:realbasis}, the transformed $C$
is real. On its real image $C^2=-I$. Choose a real unit vector $v$
there and take $w=-Cv$, then repeat on the orthogonal complement
of this pair inside the image. The four columns give a real $X'$
as above. Thus we may use two real factors with coupling
$(1-c^2)U_k$. The adjoint product follows by taking adjoints.
The matrix in \eqref{eq:symp-C} and the new coupling have polynomial
bit cost. Only the rank-four projector $CC^\dagger$ and the action
of $C$ are needed to recover the real pairs, so the rounding
argument of \cref{prop:realbasis} applies unchanged.
\end{proof}

\paragraph{Strict improvement over testing the supplied factors.}
Take four modes, $A=\diag(1,2,3,4)$ and $D$ real skew with all
strictly upper triangular entries one. Use one interaction with
orbital matrix
\begin{align*}
 Y=\tfrac15\begin{pmatrix}
 3&0&4\ii&0\\
 0&3&0&-4\ii\\
 4\ii&0&3&0\\
 0&-4\ii&0&3
 \end{pmatrix}.
\end{align*}
Here $G=I$ and $YJY^\top=J$, so the replacement passes in the
original basis. On the other hand, the conditions on $A,D$
in \eqref{eq:realspace} force $S$ to be a real scalar multiple
of the identity. The first pair has $(B_r)_{14}=-12\ii/25$,
so the original system has no nonsingular solution.

\end{document}